\documentclass[10pt,reqno]{amsart}

\ifdefined\XeTeXversion
  \usepackage{amsmath,amssymb,amsthm}
\else
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{lmodern}
  \usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\fi
\usepackage{cite}
\usepackage{enumerate}
\ifdefined\XeTeXversion\else
  \usepackage{microtype}
\fi
\usepackage[
colorlinks=true,
linkcolor=blue,
citecolor=blue,
urlcolor=blue,
]{hyperref}
\hypersetup{pdftitle={Traces of nilpotent and quasinilpotent nuclear operators},
            pdfauthor={Longfa Sun}}
\makeatletter
\@ifundefined{subjclassname@2020}{%
  \@namedef{subjclassname@2020}{\textup{2020} Mathematics Subject Classification}}{}
\makeatother

\numberwithin{equation}{section}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{problem}{Problem}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\theoremstyle{plain}

\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\conv}{conv}

\newcommand{\C}{\mathbb C}
\newcommand{\N}{\mathcal N}
\newcommand{\OO}{\mathcal L}
\newcommand{\HS}{\mathrm{HS}}
\newcommand{\E}{\mathbb E}
\newcommand{\prob}{\mathbb P}
\newcommand{\av}{\operatorname{av}}
\allowdisplaybreaks[2]
\title[Traces of nilpotent nuclear operators]{Traces of nilpotent and quasinilpotent\\ nuclear operators}
\author[L. Sun]{Longfa Sun}
\address[L. Sun]{Hebei Key Laboratory of Physics and Energy Technology, School of Mathematics and Physics, North China Electric Power University, Baoding 071003, China}
\email{sun.longfa@ncepu.edu.cn}

\author{Yinghua Sun}
\address[Y. Sun]{School of Mathematical Sciences, Xiamen University, Xiamen 361005, China}
\email{sunak87@163.com}

\thanks{
This work is supported by the Fundamental Research Funds for the Central Universities (Grant No. 2025MS178).}


\begin{document}
\begin{abstract}
We construct a separable reflexive complex Banach space $X$ with the hereditary approximation property such that for every nuclear operator $T$ on $X$ and every positive integer $p$,
\[
 T^p=0\quad\Longrightarrow\quad\tr_X T=0.
\]
Yet there is a nuclear operator $Q$ on $X$ such that
\[
 \sigma(Q)=\{0\},\quad\tr_X Q=1.
\]
This answers Question~7 of Johnson and Szankowski in the negative. We can choose $Q$ at distance one in nuclear norm from the nilpotent nuclear operators. Every subquotient of $X$ or $X^*$ has the metric approximation property for every finite nest. The approximation property fails for a countably infinite nest in $X$ and its annihilator nest in $X^*$. We also construct an isometrically self-dual space with the same trace properties on all its finite powers.

\end{abstract}
\maketitle \markboth{Traces of nuclear operators}{Nilpotent and quasinilpotent operators}

\section{Introduction}\label{sec:intro}

Let $X$ be a complex Banach space. We say that $X$ has the \emph{approximation property} (AP) if for every compact set $K\subset X$ and every $\varepsilon>0$ there is a bounded finite-rank operator $P$ on $X$ such that
\[
 \sup_{x\in K}\|Px-x\|<\varepsilon.
\]
If $P$ can always be chosen contractive, $X$ has the \emph{metric approximation property}. If every closed subspace of $X$ has the AP, then $X$ has the \emph{hereditary approximation property} (HAP). We denote this class of spaces by $\mathrm{HAP}$.

An operator $T$ on $X$ is \emph{nuclear} if it admits a representation
\[
 T=\sum_i x_i f_i^*,\quad x_i\in X,\quad f_i^*\in X^*,\quad
 \sum_i\|x_i\|\|f_i^*\|<\infty,
\]
where $(x_i f_i^*)x=f_i^*(x)x_i$. We write $\N(X)$ for the space of nuclear operators. The nuclear norm $\|T\|_{\N(X)}$ is the infimum of the last sum over all representations of $T$.

If $X$ has the AP, Grothendieck's theorem \cite[Ch.~I, \S5, Proposition~35]{G} ensures that the trace of $T$ is well defined by
\[
 \tr_X T:=\sum_i f_i^*(x_i).
\]
Let $(\lambda_i(T))$ be the nonzero eigenvalues of $T$, repeated according to their algebraic multiplicities. Following Johnson and Szankowski \cite[pp.~1988--1989]{JS}, we write $\OO$ for the class of spaces $X$ with the AP for which the Lidskii trace formula
\begin{equation}\label{eq:lidskii}
 \tr_X T=\sum_i\lambda_i(T)
\end{equation}
holds for every $T\in\N(X)$ with $\sum_i|\lambda_i(T)|<\infty$.

An operator $T$ is \emph{nilpotent} if $T^p=0$ for some positive integer $p$ and \emph{quasinilpotent} if $\sigma(T)=\{0\}$. Every nilpotent operator on a nonzero space is quasinilpotent. Since a quasinilpotent operator has no nonzero eigenvalues, the sum in \eqref{eq:lidskii} is empty. Thus
\[
 X\in\OO,\quad T\in\N(X),\quad \sigma(T)=\{0\}
 \quad\Longrightarrow\quad \tr_X T=0.
\]

In the setting of Fredholm kernels, Grothendieck \cite[Ch.~I, \S5, Remark~15 and pp.~177--178]{G} had already asked whether the trace must vanish in the nilpotent and quasinilpotent cases. For spaces with the AP, Figiel and Johnson \cite[Theorem~3.2]{FJ} proved that the vanishing of the trace on all quasinilpotent nuclear operators is sufficient for \eqref{eq:lidskii} to hold whenever the eigenvalues are absolutely summable. A sketch of their proof had appeared in the paper of Johnson and Szankowski \cite[Theorem~4.2]{JS14}.

Consequently, if $X$ has the AP and $X\notin\OO$, there is a quasinilpotent nuclear operator on $X$ with nonzero trace. The following question of Johnson and Szankowski \cite[Question~7, p.~1999]{JS} concerns the smaller class of nilpotent operators.

\begin{problem}\label{prob:JS7}
Let $X$ be a complex Banach space with the AP. If $X\notin\OO$, must there exist a nilpotent operator $T\in\N(X)$ such that $\tr_X T\ne0$?
\end{problem}

Equivalently, does it suffice to test \eqref{eq:lidskii} on nilpotent nuclear operators? Our main theorem answers Problem~\ref{prob:JS7} in the negative.

\begin{theorem}\label{thm:main}
There is a sequence $(E_j)_{j\ge1}$ of finite-dimensional complex Banach spaces such that
\[
 X:=\Big(\bigoplus_{j\ge1}E_j\Big)_{\ell_2}
\]
has the following properties.
\begin{enumerate}[(i)]
\item There exists $T\in\N(X)$ such that
\[
 \sigma(T)=\{0\},\quad \tr_X T=1.
\]
\item For every $T\in\N(X)$ and every integer $p\ge1$,
\[
 T^p=0\quad\Longrightarrow\quad \tr_X T=0.
\]
\end{enumerate}
\end{theorem}

By (i), $X\notin\OO$. Part (ii) rules out a nilpotent counterexample of any order on the same space. It follows from the direct sum representation that $X$ is separable and reflexive. Moreover, the projections onto the first finitely many summands are contractions and converge to the identity uniformly on compact sets, so $X$ has the metric approximation property.

The case $p=2$ of (ii) already implies that $X$ has the HAP. We recall the argument of Johnson and Szankowski \cite[p.~1989]{JS}. Suppose that a closed subspace $Y$ fails to have the AP. By Grothendieck's theorem \cite[Ch.~I, \S5, Proposition~35]{G}, we can choose $y_i\in Y$ and $y_i^*\in Y^*$ such that, after normalization,
\[
 \sum_i\|y_i\|\|y_i^*\|<\infty,\quad
 \sum_i y_i y_i^*=0\ \text{on }Y,\quad
 \sum_i y_i^*(y_i)=1.
\]
By the Hahn--Banach theorem, each $y_i^*$ has a norm-preserving extension $x_i^*\in X^*$. Then
\[
 B:=\sum_i y_i x_i^*\in\N(X),\quad B(X)\subseteq Y,\quad B|_Y=0.
\]
It follows that $B^2=0$ and $\tr_X B=1$, contrary to (ii).

In two related examples the trace formula already fails for operators of square zero. Reinov \cite[Theorem~4.7]{Re} constructed an $\ell_2$-sum of finite-dimensional spaces on which a nuclear operator of square zero has trace one. Tong, Sun and Cai \cite[Theorem~1.1]{TSC} found such an operator on a separable reflexive space with the HAP and a $1$-symmetric basis. Their example answers Question~6 of Johnson and Szankowski \cite[p.~1999]{JS} in the negative.

The answers to Questions~6 and~7 can be summarized by the strict inclusions
\[
 \boxed{\OO\subsetneq
 \left\{X:
 \begin{gathered}
 X\text{ has the AP and }\tr_X T=0\\
 \text{for every nilpotent }T\in\N(X)
 \end{gathered}
 \right\}
 \subsetneq\mathrm{HAP}}.
\]
The first inclusion follows from \eqref{eq:lidskii} and is strict by Theorem~\ref{thm:main}. The square-zero argument above proves the second inclusion, and the example of Tong, Sun and Cai \cite[Theorem~1.1]{TSC} shows that it is strict.

A related distinction occurs for traces on operator ideals. Dykema and Kalton \cite[Examples~1.5]{DK} constructed an ideal $\mathcal J$ on a Hilbert space $\mathcal H$ containing a quasinilpotent $Q$ outside the commutator subspace $\mathcal K:=[\mathcal J,\mathcal L(\mathcal H)]$. Choose a linear functional $\ell$ on $\mathcal J/\mathcal K$ with $\ell(Q+\mathcal K)=1$. Then $A\mapsto\ell(A+\mathcal K)$ is a trace on $\mathcal J$. It vanishes on every nilpotent $N\in\mathcal J$. Indeed, if $N^p=0$ and $P_i$ is the orthogonal projection onto $\ker N^i\ominus\ker N^{i-1}$, then
\[
 N=\sum_{1\le i<j\le p}P_iNP_j
  =\sum_{1\le i<j\le p}[P_i,P_iNP_j]\in\mathcal K.
\]
In Theorem~\ref{thm:main} we use the canonical trace on the full nuclear ideal $\N(X)$.

The two trace conditions in Theorem~\ref{thm:main} have consequences for approximation by operators preserving a family of subspaces. A family $\mathcal M$ of closed subspaces of a Banach space $Y$ is a \emph{nest} if
\[
 M,N\in\mathcal M\quad\Longrightarrow\quad
 M\subseteq N\quad\text{or}\quad N\subseteq M.
\]
Since every operator leaves both the zero subspace and the whole space invariant, we may assume that $0,Y\in\mathcal M$. The pair $(Y,\mathcal M)$ has the AP if, for every compact set $K\subset Y$ and every $\varepsilon>0$, there is a bounded finite-rank operator $P$ on $Y$ such that
\[
 P(M)\subseteq M\quad(M\in\mathcal M),\quad
 \sup_{y\in K}\|Py-y\|<\varepsilon.
\]
If $P$ can always be chosen contractive, we say that $(Y,\mathcal M)$ has the metric approximation property.

Let $Y$ have the AP. Figiel and Johnson \cite[Corollary~2(2) and Theorem~3.2]{FJ} showed that the AP for every finite nest in $Y$ is equivalent to the vanishing of the trace on all nilpotent nuclear operators on $Y$. The AP for every nest in $Y$ is equivalent to $Y\in\OO$. We apply these equivalences to the space $X$ of Theorem~\ref{thm:main} and its dual.

\filbreak
\begin{corollary}\label{cor:nests}
Let $X$ be the space constructed in Theorem~\ref{thm:main}.
\begin{enumerate}[(a)]
\item Let $Y=X$ or $X^*$ and let $U\subseteq V$ be closed subspaces of $Y$. For every finite nest $\mathcal F$ in $V/U$,
\[
 (V/U,\mathcal F)\ \text{has the metric approximation property}.
\]
\item There is a countably infinite nest $\mathcal C$ in $X$ such that
\[
 (X,\mathcal C)\ \text{and}\ (X^*,\mathcal C^\perp)\ \text{both fail the AP},
 \quad\mathcal C^\perp:=\{M^\perp:M\in\mathcal C\}.
\]
\end{enumerate}
\end{corollary}

Figiel and Johnson \cite[Theorem~3.2(4)]{FJ} also related the Lidskii trace formula to approximation of quasinilpotent nuclear operators by finite-rank nilpotents in nuclear norm. On our space one can preserve a prescribed power identity in the nilpotent case and compute an exact distance in the quasinilpotent case.

\begin{corollary}\label{cor:q7-distance}
Let $X$ be as in Theorem~\ref{thm:main}. Set
\[
 \mathcal D:=\{N\in\N(X):N^p=0\text{ for some integer }p\ge1\},
\]
\[
 \mathcal D_{\rm fin}:=\{N\in\mathcal D:\rank N<\infty\}.
\]
\begin{enumerate}[(i)]
\item If $N\in\N(X)$ satisfies $N^p=0$ for a positive integer $p$, there are finite-rank operators $F_m$ such that
\[
 F_m^p=0,\quad\|F_m-N\|_{\N(X)}\to0.
\]
\item There exist quasinilpotent nuclear operators $Q_0,Q_1$ on $X$ such that $Q_0$ belongs to the closure of $\mathcal D_{\rm fin}$ in nuclear norm, $Q_1-Q_0$ is a rank-one projection of norm one, and
\[
 \tr_X Q_1=1,\quad
 \dist_{\N(X)}(Q_1,\mathcal D)
 =\dist_{\N(X)}(Q_1,\mathcal D_{\rm fin})=1.
\]
\end{enumerate}
\end{corollary}

The choice of coordinates in Theorem~\ref{thm:main} can be made so that both trace conclusions hold on $X\oplus_2 X^*$ and on every finite $\ell_2$-sum of copies of this space. Each of these spaces is linearly isometric to its dual. We prove this in Proposition~\ref{prop:q7-finite-powers}.

We now outline the proof of Theorem~\ref{thm:main}. For (i) we seek a quasinilpotent nuclear operator $S$ of trace zero and a rank-one perturbation $T:=S+uf^*$ such that
\[
 f^*S^ku=\frac{(-1)^k}{(k+1)!}\quad(k\ge0).
\]
The identity for $k=0$ implies $\tr_X T=1$. Using all the moments in the power series for the resolvent, we obtain
\[
 1-zf^*(I-zS)^{-1}u=e^{-z}\ne0\quad(z\in\C).
\]
Reversing the sign of the shift in an example of Tcaciuc \cite[example following Proposition~2.4]{Tc} produces the same moments. Indeed, on $\ell_2$ take
\[
 Se_n=-\frac{e_{n+1}}{n},\quad u=e_1,\quad f^*e_n=\frac{1}{n}.
\]
Then $S^ke_1=(-1)^ke_{k+1}/k!$. The singular values $1/n$ are not summable, so this shift is not nuclear by \eqref{eq:nuclear-singular}. We distribute the moments among finite-dimensional blocks and choose the norm on each block so that the nuclear norms of the scaled shifts are summable.

For (ii), let $T\in\N(X)$ now be arbitrary and suppose that $T^p=0$ for some positive integer $p$. We work with an arbitrary nuclear representation of $T$. Factoring $T=DC$ through $\ell_2$, we obtain a Hilbert--Schmidt matrix $A:=CD$ for which
\[
 \tau(A):=\sum_i A_{ii}=\tr_X T,\quad
 T^p=0\ \Longrightarrow\ A^{p+1}=0.
\]
Absolute convergence of the diagonal sum in the chosen basis does not suffice to show that $A$ is of trace class. For fixed $d:=p+1$ we therefore construct trace-class operators $h_{d,k}(A)$ and find a single sequence of integers $k$ along which
\[
 \tr h_{d,k}(A)\to\tau(A)\quad\text{and}\quad \tr h_{d,k}(A)\to0.
\]
Only the second limit uses nilpotence.

For the first limit we decompose $A$ as
\[
 A=R+\sum_j B_j.
\]
To recover the diagonal sum of $R$, we average the traces of truncations of its singular value decomposition. Our comparison of row norms and singular values in this step is motivated by the work of Tong, Sun and Cai \cite[Lemmas~3.1 and~3.5]{TSC}. The matrices $B_j$ involve random changes of coordinates in the blocks. Since we fix the coordinates before choosing $T$, we need an estimate that holds uniformly over all possible nuclear representations. We obtain it by combining the concentration inequality of E.~S.~Meckes and M.~W.~Meckes \cite[Corollary~17]{MM} with a covering argument.

In Section~\ref{sec:q7body} we construct the blocks and prove (i) under a condition on the coordinates. Section~\ref{sec:trace} establishes the estimates for $h_{d,k}$. We decompose $A$ in Section~\ref{sec:split} and use the column estimates of Section~\ref{sec:cut} to recover the diagonal sum of $R$ in Section~\ref{sec:one}. Section~\ref{sec:random} supplies the coordinates and the uniform estimate for the random terms. In Section~\ref{sec:last} we choose the common sequence of scales and complete the proof of Theorem~\ref{thm:main}. We prove Corollaries~\ref{cor:nests} and~\ref{cor:q7-distance} in Section~\ref{sec:nests} and treat finite direct sums in Section~\ref{sec:q7-finite-powers}.

\section{The space and a quasinilpotent nuclear operator}\label{sec:q7body}

We construct the blocks $E_j$ so that the nuclear norm of a cyclic shift is small compared with $\dim E_j$. For this we need only the inclusions in \eqref{eq:q7atoms}. To treat arbitrary nuclear representations in Section~\ref{sec:split}, we also need the decompositions of vectors in the two unit balls in \eqref{eq:q7decomp}.

For vectors, $\|\cdot\|_2$ denotes the Euclidean norm. We use $u\lesssim v$ to mean that $u\le Cv$ with a constant independent of the dimensions and indices under consideration. A subscript indicates which parameters $C$ may depend on. We use $u\asymp v$ if $u\lesssim v$ and $v\lesssim u$. Logarithms without a subscript are natural.

For $j\ge1$ let $N_j:=2^j$. On $\C^{N_j}$ let $C_j$ be the cyclic shift sending $e_h$ to $e_{h+1}$ for $h<N_j$ and $e_{N_j}$ to $e_1$. In this section the operators $W_j$ are unitaries such that
\begin{equation}\label{eq:q7flat}
 U_j:=W_j C_j W_j^*,\quad
 \max_{r,s}|(U_j)_{rs}|\lesssim\sqrt{\frac{j}{N_j}}
 \quad\text{for all sufficiently large }j.
\end{equation}
In Section~\ref{sec:random} we choose such a sequence so that the uniform estimate needed for (ii) also holds. We identify a functional with a column $f$ acting by $x\mapsto f^*x$. The star on a matrix denotes its Euclidean adjoint.

\subsection{Two symmetric norms}

Let $\theta:=1/6$ and $b:=3/4$. For $x\in\C^{N_j}$ let $x_1^\downarrow\ge\cdots\ge x_{N_j}^\downarrow$ denote the decreasing rearrangement of the moduli of its coordinates. We partition the ranks into the sets
\[
 I_0:=\{1,2\},\quad I_\ell:=(2^\ell,2^{\ell+1}]\cap\mathbb Z
 \quad (1\le\ell<j).
\]
We use two sequences of weights,
\[
 w_\ell:=\left(1+\frac{\ell}{j^\theta}\right)^b,\quad
 \widetilde w_\ell:=w_\ell\max\left\{1,\frac{\ell}{j^{\frac{9}{10}}}\right\}^{6}.
\]
For either sequence $v$, we define the norm $P_v$ by specifying its dual norm
\[
 P_v^*(y):=
 \left(\sum_{\ell=0}^{j-1} v_\ell^{-2}
           \sum_{r\in I_\ell}(y_r^\downarrow)^2\right)^{\frac{1}{2}}.
\]
For a permutation $\pi$ of the coordinates, let
\[
 d_\pi(y)^2:=\sum_{\ell=0}^{j-1} v_\ell^{-2}
              \sum_{r\in I_\ell}|y_{\pi(r)}|^2.
\]
Since $v_\ell^{-2}$ is decreasing, it follows from the rearrangement inequality and duality that
\[
 P_v^*(y)=\max_\pi d_\pi(y),\quad
 P_v(x):=\sup_{P_v^*(y)\le1}|y^*x|.
\]
Thus both norms are invariant under permutations and changes of phase. A coordinate restriction is contractive for $P_v^*$, hence also for $P_v$ by duality. More generally, a diagonal operator with entries of modulus at most one is contractive for both norms. Let $M_j:=P_w$ and $\widetilde M_j:=P_{\widetilde w}$. As $1\le w_\ell\le\widetilde w_\ell$,
\[
 \widetilde M_j^*(y)\le M_j^*(y)\le\|y\|_2,
 \quad \|x\|_2\le M_j(x)\le\widetilde M_j(x).
\]
Both primal norms take the value one on $e_r$, since $\max_r |y_r|\le P_v^*(y)$ and $P_v^*(e_r)=1$.

We first estimate these norms in terms of the rearranged coordinates and use the estimates to control the tails. Let $x_{[d]}$ denote the vector obtained by retaining the $d$ largest coordinates of $x$ in modulus, breaking ties by coordinate order. We use the two cutoffs
\begin{equation}\label{eq:cutoffs}
 L_j:=2^{\lfloor j^{\frac{9}{10}}\rfloor},\quad
 K_j:=2^{\lfloor j^{\frac{99}{100}}\rfloor}.
\end{equation}
The two cutoffs compensate for different powers of the factor $a_j=\sqrt j\log(j+2)$ used for large $j$ below. This factor makes $\sum_j a_j^{-2}$ finite. The comparison of the dual norms involves $a_j$ times the first tail bound in \eqref{eq:q7tails}, while the pairing in \eqref{eq:q7pairing} involves $a_j^2$ times the second. We therefore choose the exponents so that
\begin{align*}
 b\left(\frac{9}{10}-\theta\right)=&\frac{11}{20}>\frac{1}{2},\\
 b\left(\frac{99}{100}-\theta\right)
       +6\left(\frac{99}{100}-\frac{9}{10}\right)=&\frac{463}{400}>1.
\end{align*}
We also need $\log_2 K_j=o(j)$ in Section~\ref{sec:random} and $m^{b-1}\log m\to0$ in Section~\ref{sec:one}. The next lemma relates the weights to the two tail estimates.

\begin{lemma}\label{lem:norm}
Let $j\ge1$ and $x,h\in\C^{N_j}$. The following estimates hold with constants independent of $j$.
\begin{enumerate}[(i)]
\item For each of the weights $v=w$ and $v=\widetilde w$, we have
\begin{equation}\label{eq:q7norm}
 P_v(x)\asymp H_v(x):=
 \left(\sum_{\ell=0}^{j-1} v_\ell^2
           \sum_{r\in I_\ell}(x_r^\downarrow)^2\right)^{\frac{1}{2}}.
\end{equation}
\item The tails satisfy
\begin{equation}\label{eq:q7tails}
 \begin{split}
 \|x-x_{[L_j]}\|_2\lesssim& j^{-\frac{11}{20}} M_j(x),\\
 \|x-x_{[K_j]}\|_2\lesssim& j^{-\frac{463}{400}}\widetilde M_j(x).
 \end{split}
\end{equation}
\item The dual norms satisfy
\begin{equation}\label{eq:q7dualcomparison}
 M_j^*(h)\le \widetilde M_j^*(h)+Cj^{-\frac{11}{20}}\|h\|_2.
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
By rearrangement and then Cauchy--Schwarz,
\[
 |y^*x|\le\sum_{r=1}^{N_j}x_r^\downarrow y_r^\downarrow
          \le H_v(x)P_v^*(y).
\]
Taking the supremum over the dual unit ball, we obtain $P_v\le H_v$. For the converse estimate up to a constant, we first compare the weights. Each of the ratios
\[
 \frac{j^\theta+k}{j^\theta+\ell},\quad
 \frac{\max\{j^{\frac{9}{10}},k\}}{\max\{j^{\frac{9}{10}},\ell\}}
\]
is at most $1+k-\ell$ for $0\le\ell\le k<j$. Hence
\[
 \sum_{\ell=0}^k 2^\ell v_\ell^{-2}
 \le 2^k v_k^{-2}\sum_{h=0}^\infty 2^{-h}(1+h)^{2b+12}
 \lesssim 2^k v_k^{-2}.
\]
By symmetry we may assume that $x=x^\downarrow$. Let
\[
 z_k:=x_{\min I_k},\quad
 y_r:=\max_{\ell\le k<j}v_k^2z_k\quad(r\in I_\ell).
\]
Then $y=y^\downarrow$ and $y_r\ge v_\ell^2x_r$ for $r\in I_\ell$. It follows that $y^*x\ge H_v(x)^2$ and
\[
 P_v^*(y)^2
 \le 2\sum_{\ell=0}^{j-1}2^\ell v_\ell^{-2}
           \sum_{k=\ell}^{j-1}v_k^4 z_k^2
 \lesssim\sum_{k=0}^{j-1}2^k v_k^2 z_k^2
 \lesssim H_v(x)^2.
\]
For the second inequality we interchange the sums and use the preceding estimate for the weights. For the last one we use $x_r\ge z_k$ on $I_{k-1}$ for $k\ge1$ and the bounded ratios $v_k/v_{k-1}$. We estimate the term with $k=0$ directly. We obtain $H_v(x)^2\le P_v(x)P_v^*(y)\lesssim P_v(x)H_v(x)$, which proves \eqref{eq:q7norm}.

The norms $M_j,\widetilde M_j$ agree on all vectors supported on at most $L_j$ coordinates. Indeed, the dual norms agree on these vectors, and contractivity of coordinate restrictions allows us to take the supremum in the duality formula over vectors with the same support restriction. For $r\in I_\ell$, we have
\begin{align*}
 r>L_j \Longrightarrow&\ \ell\ge\lfloor j^{\frac{9}{10}}\rfloor,\quad w_\ell\gtrsim j^{\frac{11}{20}},\\
 r>K_j \Longrightarrow&\ \ell\ge\lfloor j^{\frac{99}{100}}\rfloor,\quad
 \widetilde w_\ell\gtrsim j^{\frac{463}{400}}.
\end{align*}
Applying these lower estimates to the corresponding terms in $H_v(x)^2$ and using \eqref{eq:q7norm}, we get \eqref{eq:q7tails}.

Let $h$ be arbitrary and let $x$ belong to the unit ball of $M_j$. By duality on the retained coordinates and Cauchy--Schwarz on the remaining ones,
\[
 |h^*x|\le\widetilde M_j^*(h)\widetilde M_j(x_{[L_j]})
           +\|h\|_2\|x-x_{[L_j]}\|_2.
\]
Since $\widetilde M_j(x_{[L_j]})=M_j(x_{[L_j]})\le1$, we can apply the first estimate in \eqref{eq:q7tails} and take the supremum over $x$. This proves \eqref{eq:q7dualcomparison}.
\end{proof}

\subsection{The blocks and their duals}

The second inequality in \eqref{eq:q7tails} of Lemma~\ref{lem:norm} controls the error when we retain only $K_j$ coordinates of each vector in the pairing associated with $U_j$. Let $a_j:=\sqrt j\log(j+2)$ for all sufficiently large $j$ and $a_j:=1$ on an initial segment. We shall fix its length after verifying \eqref{eq:q7decomp}. Let
\[
 \eta_j:=\|U_j\|_{\widetilde M_j\to\widetilde M_j^*}
       =\|U_j^*\|_{\widetilde M_j\to\widetilde M_j^*}.
\]
The equality follows by interchanging $x,y$ in the supremum of $|y^*U_jx|$ over the unit ball of $\widetilde M_j$ in both variables. For such $x,y$ let $x':=x_{[K_j]}$, $y':=y_{[K_j]}$. By unitarity,
\begin{align*}
 |y^*U_jx|
 \le& |(y')^*U_jx'|+\|y-y'\|_2\|x\|_2+\|y'\|_2\|x-x'\|_2\\
 \le& \|y'\|_1\|x'\|_1\max_{r,s}|(U_j)_{rs}|+Cj^{-\frac{463}{400}}.
\end{align*}
Here we used \eqref{eq:q7tails} in the last inequality. Since $\max\{\|x'\|_1,\|y'\|_1\}\le\sqrt{K_j}$, we get
\begin{equation}\label{eq:q7pairing}
 \eta_j\le K_j\max_{r,s}|(U_j)_{rs}|+Cj^{-\frac{463}{400}},
 \quad a_j^2\eta_j=o(1).
\end{equation}
Indeed, by \eqref{eq:q7flat} and $\log_2 K_j=o(j)$, we have
\[
 a_j^2\eta_j\lesssim
   j^{\frac{3}{2}}\log^2(j+2)\,2^{-\frac{j}{2}+o(j)}
   + j^{-\frac{63}{400}}\log^2(j+2)=o(1).
\]
We choose the initial segment long enough that $a_j^2\eta_j\le1$ for all $j$. This is possible since $\eta_j\le1$ for every $j$ by the Euclidean comparisons. To see why we need the larger weights, recall that
\[
 M_j(x)\lesssim\max_{\ell<j}w_\ell\,\|x\|_2
            \lesssim j^{\frac{5}{8}}\|x\|_2.
\]
Thus $M_j^*(U_je_1)\gtrsim j^{-5/8}$ by duality. Since $M_j(e_1)=1$, we would have
\[
 a_j^2\|U_j\|_{M_j\to M_j^*}
     \gtrsim a_j^2j^{-\frac{5}{8}}\to\infty.
\]
Let $B_P$ denote the closed unit ball of a norm $P$ and $B_2$ the Euclidean unit ball in the relevant dimension. We define $E_j$ on $\C^{N_j}$ and $X$ by
\begin{equation}\label{eq:q7space}
 \begin{split}
 B_{E_j}:=&\conv\bigl(a_jB_{\widetilde M_j}\cup
       (B_2\cap a_j^{-1}U_j^*B_{\widetilde M_j^*})\bigr),\\
 X:=&\left(\bigoplus_{j\ge1} E_j\right)_{\ell_2}.
 \end{split}
\end{equation}
For a closed, convex, balanced neighborhood $K$ of zero, let
\[
 K^\circ:=\{f:\sup_{x\in K}|f^*x|\le1\}.
\]
The polar of the convex hull of two balls is the intersection of their polars. Taking polars again yields the corresponding identity for intersections, since the balls here are compact and $K^{\circ\circ}=K$. In particular,
\[
 (a_j^{-1}U_j^* B_{\widetilde M_j^*})^\circ
          =a_j U_j^* B_{\widetilde M_j}.
\]
It follows that
\begin{equation}\label{eq:q7polar}
 B_{E_j^*}=a_j^{-1}B_{\widetilde M_j^*}\ \cap\ \conv\bigl(B_2\ \cup\ a_j U_j^* B_{\widetilde M_j}\bigr).
\end{equation}
We shall use the inclusions
\begin{equation}\label{eq:q7atoms}
 a_j B_{\widetilde M_j}\subset B_{E_j},\quad
 a_j U_j^* B_{\widetilde M_j}\subset B_{E_j^*},
\end{equation}
since $a_j\widetilde M_j^*(a_jU_j^*t)\le a_j^2\eta_j\widetilde M_j(t)\le1$ for $t\in B_{\widetilde M_j}$. The convex hulls in \eqref{eq:q7space} and \eqref{eq:q7polar} are both contained in $a_jB_2$. Taking polars, we obtain
\[
 a_j^{-1}B_2\subset B_{E_j},B_{E_j^*}\subset a_j B_2.
\]
In particular the initial blocks with $a_j=1$ are Euclidean.

We next decompose vectors in the two unit balls. We need a support estimate for one part and both a Euclidean and a dual estimate for the remainder.

\begin{lemma}\label{lem:blocks}
Suppose that \eqref{eq:q7flat} holds. We can choose the initial segment on which $a_j=1$ so that for every $j\ge1$ and every $x\in B_{E_j}$, $f\in B_{E_j^*}$, there are vectors $e,g,s,t\in\C^{N_j}$ satisfying
\begin{equation}\label{eq:q7decomp}
 \begin{gathered}
 x=e+a_j s,\quad f=g+a_j U_j^*t,\quad
 \|e\|_2,\|g\|_2\le1,\\
 a_j M_j^*(U_je)\le2,\quad a_j M_j^*(g)\le2,\\
 |\supp s|,|\supp t|\le K_j,\quad
 M_j(s),M_j(t)\le1.
 \end{gathered}
\end{equation}
\end{lemma}

\begin{proof}
We suppress $j$ temporarily. For two unit balls $B_P,B_Q$ we have
\[
 \conv(B_P\cup B_Q)=\{v+w:P(v)+Q(w)\le1\}.
\]
Indeed, we can group the terms of a convex combination according to the two balls. Conversely, we use the coefficients $P(v),Q(w)$ and assign the remaining mass to zero. Applying this identity in \eqref{eq:q7space} and \eqref{eq:q7polar}, we can write $x=e_0+a s_0$, $f=g_0+aU^*t_0$ with
\[
 \max\{\|e_0\|_2,a\widetilde M^*(Ue_0)\}
       +\widetilde M(s_0)\le1,\quad
 \|g_0\|_2+\widetilde M(t_0)\le1,\quad a\widetilde M^*(f)\le1.
\]
We now truncate the two vectors and absorb the tails into the remainders. Let
\[
 s:=(s_0)_{[K]},\quad t:=(t_0)_{[K]},\quad
 e:=e_0+a(s_0-s),\quad g:=g_0+aU^*(t_0-t).
\]
The restrictions to the retained coordinates and to their complements are contractions. In particular $M(s)\le\widetilde M(s_0)$ and $M(t)\le\widetilde M(t_0)$. By \eqref{eq:q7tails} and unitarity,
\begin{align*}
 \|e\|_2\le& \|e_0\|_2+C a j^{-\frac{463}{400}}\widetilde M(s_0)\le1,\\
 \|g\|_2\le& \|g_0\|_2+C a j^{-\frac{463}{400}}\widetilde M(t_0)\le1
\end{align*}
for large $j$, since $a j^{-463/400}=o(1)$. Also
\begin{align*}
 a\widetilde M^*(Ue)\le& a\widetilde M^*(Ue_0)
                +a^2\eta_j\widetilde M(s_0-s)\le1,\\
 a\widetilde M^*(g)\le& a\widetilde M^*(f)
                +a^2\eta_j\widetilde M(t)\le1+a^2\eta_j.
\end{align*}
The second estimate uses $g=f-aU^*t$. Combining \eqref{eq:q7dualcomparison} and \eqref{eq:q7pairing}, we get
\[
 a\max\{M^*(Ue),M^*(g)\}
 \le 1+a^2\eta_j+C a j^{-\frac{11}{20}}=1+o(1),
\]
since $a j^{-11/20}=j^{-1/20}\log(j+2)$ for large $j$. This proves \eqref{eq:q7decomp} for all sufficiently large indices. We enlarge the initial segment if necessary and take $s:=0$, $t:=0$, $e:=x$ and $g:=f$ on that segment. Both dual estimates now follow from $M^*\le\|\cdot\|_2$.
\end{proof}

For the given sequence of unitaries we now fix the initial segment as in Lemma~\ref{lem:blocks}.

\subsection{A quasinilpotent nuclear operator of trace one}

Let $\Pi_r$ denote the projection onto the first $r$ blocks of $X$. We have
\[
 \|I-\Pi_r\|\le1,\quad
 \|(I-\Pi_r)x\|_X^2=\sum_{j>r}\|x_j\|_{E_j}^2\to0.
\]
For a compact set $K\subset X$ and a finite $\varepsilon$-net $D\subset K$,
\[
 \sup_{x\in K}\|(I-\Pi_r)x\|_X
 \le\varepsilon+\max_{y\in D}\|(I-\Pi_r)y\|_X.
\]
Thus the finite-rank contractions $\Pi_r$ converge to the identity uniformly on compact sets, so the space has the metric approximation property. For any nuclear representation $B=\sum_i x_i f_i^*$,
\[
 \tr(\Pi_r B|_{\Pi_rX})=\sum_i f_i^*(\Pi_r x_i)
    \to \sum_i f_i^*(x_i)=\tr_X B.
\]
We compute the trace on the finite-dimensional range of the projection and pass to the limit by dominated convergence, with summable majorant $\|f_i\|\|x_i\|$. This also proves directly that $\tr_X B$ is independent of the representation. Taking the infimum over all representations, we obtain $|\tr_X B|\le\|B\|_{\N(X)}$.

\begin{proof}[Proof of Theorem~\ref{thm:main}(i) under \eqref{eq:q7flat}]
We first remove one term from each cyclic shift to obtain a direct sum $S$ of nilpotent operators. We then choose a rank-one perturbation of $S$ by prescribing the moments $f^*S^ku$.

From the expansion $U_j=\sum_{h=1}^{N_j} e_h(U_j^*e_h)^*$ and \eqref{eq:q7atoms}, we obtain
\[
 \|U_j\|_{\N(E_j)}
 \le \sum_{h=1}^{N_j}\|e_h\|_{E_j}\|U_j^*e_h\|_{E_j^*}
 \le \frac{N_j}{a_j^2}.
\]
Let $J_j:=C_j-e_1e_{N_j}^*$ be the nilpotent shift, and let $V_j:=W_jJ_jW_j^*$. Both $W_je_1$ in $E_j$ and $W_je_{N_j}$ in $E_j^*$ have norm at most $a_j$. Consequently
\[
 V_j=U_j-(W_je_1)(W_je_{N_j})^*,\quad
 \|V_j\|_{\N(E_j)}\le \frac{N_j}{a_j^2}+a_j^2.
\]
With $c:=8\exp(1)$, let
\[
 S:=\bigoplus_{j\ge1} \frac{c}{N_j}V_j.
\]
Since the coordinate inclusions and projections of $X$ have norm one, we may combine the nuclear representations of the blocks. The sum of the products of the norms in the resulting representation is at most
\[
 c\sum_{j\ge1}\left(a_j^{-2}+\frac{a_j^2}{N_j}\right)<\infty.
\]
Apart from finitely many terms, the first series is $\sum_j 1/(j\log^2(j+2))$, and the terms of the second decay exponentially. Each block is nilpotent, so $\tr_X S=\lim_{r\to\infty}\tr_X(\Pi_rS)=0$. For fixed $z\in\C$ take $r$ so large that
\[
 \|zS(I-\Pi_r)\|\le |z|c\sum_{j>r}\left(a_j^{-2}+\frac{a_j^2}{N_j}\right)<1.
\]
Since $(S\Pi_r)^{N_r}=0$, for $h\ge N_r$ we have $\|(zS)^h\|\le\|zS(I-\Pi_r)\|^h$. Thus
\[
 (I-zS)^{-1}=\sum_{h=0}^\infty z^hS^h
\]
in operator norm for every $z$, and $S$ is quasinilpotent.

For $T:=S+uf^*$, the invertibility of $I-zT$ reduces to the nonvanishing of the scalar $1-zf^*(I-zS)^{-1}u$ (see \cite[Lemma~2.1]{Tc}). We verify this directly below.

We prescribe the moments obtained by reversing the sign of the shift in \cite[example following Proposition~2.4]{Tc}. Our choice of the blocks allows us to realize them with $S$ nuclear. More precisely, we want
\[
 f^*S^ku=\frac{(-1)^k}{(k+1)!}\quad(k\ge0),\quad
 1-zf^*(I-zS)^{-1}u=e^{-z}.
\]
To assign each moment to a single block, we partition the nonnegative integers into the sets
\[
 D_1:=\{0,1\},\quad D_j:=\left[\frac{N_j}{2},N_j\right)\cap\mathbb Z\quad(j\ge2).
\]
We define $u=(u_j)$ and a functional $f^*$ with block rows $f_j^*$ by
\[
 u_j:=N_j^{-2} W_je_1,\quad
 f_j^*:=N_j^2\sum_{k\in D_j}
     \frac{\left(-\frac{N_j}{c}\right)^k}{(k+1)!}\,e_{k+1}^*W_j^*.
\]
For $k\ge1$ in $D_j$, the estimate $k!\ge(k/\exp(1))^k$ yields
\[
 \frac{\left(\frac{N_j}{c}\right)^k}{(k+1)!}
 \le \left(\frac{N_j\exp(1)}{ck}\right)^k\le4^{-k}.
\]
It follows that
\[
 \|u_j\|_{E_j}\le a_j N_j^{-2},\quad
 \|f_j\|_{E_j^*}\le a_j N_j^2\sum_{k\ge \frac{N_j}{2}}4^{-k}
                    \quad(j\ge2).
\]
These bounds are summable, so $u\in X$ and $f^*\in X^*$. For every $k\ge0$, only the block with $k\in D_j$ contributes to $f^*S^ku$. Indeed, $J_j^ke_1=e_{k+1}$ for $k<N_j$ and vanishes otherwise. Substitution of the block coordinates yields
\[
 f^*S^ku=N_j^2\frac{\left(-\frac{N_j}{c}\right)^k}{(k+1)!}
             \left(\frac{c}{N_j}\right)^kN_j^{-2}
         =\frac{(-1)^k}{(k+1)!}\quad(k\in D_j).
\]
Let $T:=S+uf^*$. Then $T$ is nuclear and $\tr_X T=\tr_X S+f^*u=1$. Since $S$ is quasinilpotent, the resolvent series converges in norm for all $z\in\C$. Hence
\[
 1-zf^*(I-zS)^{-1}u
 =1-\sum_{k=0}^\infty\frac{(-1)^kz^{k+1}}{(k+1)!}
 =\exp(-z)\ne0.
\]
With $v:=(I-zS)^{-1}u$ we have
\[
 I-zT=(I-zS)(I-zvf^*),\quad
 (I-zvf^*)^{-1}=I+\frac{zvf^*}{1-zf^*v},
\]
as is seen by multiplication. Hence $T$ has no nonzero spectral value. It is compact on the infinite-dimensional space $X$, so $0$ belongs to its spectrum. Moreover,
\[
 f^*(I-zT)^{-1}u
 =\frac{f^*(I-zS)^{-1}u}{1-zf^*(I-zS)^{-1}u}
 =\frac{e^z-1}{z},
\]
with the value one at zero. We compare coefficients in
\[
 \sum_{k\ge0}z^k f^*T^ku=\frac{e^z-1}{z}
       =\sum_{k\ge0}\frac{z^k}{(k+1)!}\quad (|z|\|T\|<1)
\]
and find that $f^*T^ku=1/(k+1)!$ for every $k$. Thus no power of $T$ vanishes.
\end{proof}

\section{A Hilbert space reduction and a trace estimate}\label{sec:trace}

The starting point for (ii) is a factorization $T=DC$ through $\ell_2$. The matrix $A:=CD$ has an absolutely convergent diagonal sum in the basis of the factorization. Since we only know that $A$ is Hilbert--Schmidt, we shall estimate the traces of a family of trace-class operators constructed from $A$.

\subsection{Singular values and traces}

We use the following facts about trace ideals \cite[Chapters~1--3]{Simon}. For a compact operator $B$ between Hilbert spaces, let $\|B\|$ denote its operator norm. We list the positive eigenvalues $s_i(B)$ of $|B|=(B^*B)^{1/2}$ in nonincreasing order with multiplicities, appending zeros if $B$ has finite rank. We fix a singular value decomposition and write
\begin{equation}\label{eq:svd}
 B=\sum_{i:s_i>0}s_i u_i v_i^*,\quad
 B_{[n]}:=\sum_{\substack{i\le n\\s_i>0}}s_i u_i v_i^*,
 \quad s_i:=s_i(B).
\end{equation}
Here $(u_i)$ and $(v_i)$ are orthonormal systems. We omit zero singular values in sums involving singular vectors and set $B_{[0]}=0$. For each $i\ge1$ we have
\begin{equation}\label{eq:approximation}
 s_i(B)=\|B-B_{[i-1]}\|=\inf_{\rank D<i}\|B-D\|.
\end{equation}
For $1\le p<\infty$ the Schatten class of order $p$ consists of those compact operators $B$ for which
\[
 \|B\|_p:=\left(\sum_i s_i(B)^p\right)^{\frac{1}{p}}<\infty.
\]
We use $\|\cdot\|_1$ for the trace norm and $\|\cdot\|_2$ for the Hilbert--Schmidt norm. In orthonormal bases,
\[
 \|B\|_{\HS}^2=\|B\|_2^2=\sum_i\|Be_i\|_2^2=\sum_{r,i}|B_{ri}|^2.
\]
On a Hilbert space $\mathcal H$ the nuclear operators coincide with the trace-class operators. For every nuclear representation $B=\sum_h x_h f_h^*$,
\begin{equation}\label{eq:nuclear-singular}
 \|B\|_{\N(\mathcal H)}=\|B\|_1=\sum_i s_i(B)
 \le\sum_h\|x_h\|_2\|f_h^*\|.
\end{equation}
For bounded $P,Q$ of compatible sizes, it follows from \eqref{eq:approximation} that
\begin{equation}\label{eq:ideal}
 s_i(PBQ)\le\|P\|\|Q\|s_i(B),\quad
 \|PBQ\|_p\le\|P\|\|B\|_p\|Q\|.
\end{equation}

On a Hilbert space we reserve $\tr B$ for trace-class operators. For such $B$ and any orthonormal basis $(e_h)$,
\[
 \sum_h |e_h^*Be_h|\le\|B\|_1,\quad
 \tr B=\sum_h e_h^*Be_h=\sum_i s_i v_i^*u_i.
\]
The diagonal sum $\tau(B)$ in \eqref{eq:tau} agrees with $\tr B$ in this case. Absolute convergence in one basis alone does not imply trace-class membership. For instance, the Hilbert--Schmidt shift $e_n\mapsto -e_{n+1}/n$ from the introduction has zero diagonal in the standard basis and $\sum_i s_i=\infty$.

For trace-class $B$ and bounded $Q$ on $\mathcal H$ we have
\begin{equation}\label{eq:cyclic}
 \tr(BQ)=\sum_i s_i v_i^*Qu_i=\tr(QB),\quad
 |\tr(BQ)|\le\|B\|_1\|Q\|.
\end{equation}
For Hilbert--Schmidt maps $K,L$ with common codomain and an orthonormal basis $(e_r)$ of that space,
\[
 K^*L=\sum_r(K^*e_r)(L^*e_r)^*.
\]
The series converges in trace norm by Cauchy--Schwarz, and
\begin{equation}\label{eq:hs-product}
 \|K^*L\|_1\le\sum_r\|K^*e_r\|_2\|L^*e_r\|_2
 \le\|K\|_2\|L\|_2.
\end{equation}

\subsection{The matrix of a nuclear representation}

Fix any choice of coordinates satisfying \eqref{eq:q7flat}. By homogeneity it suffices in (ii) to consider a representation of the form
\begin{equation}\label{eq:normalization}
 \begin{gathered}
 T=\sum_{i\ge1}\lambda_i x_i f_i^*,\quad
 \lambda_i\ge0,\quad \sum_i\lambda_i\le1,\\
 \|x_i\|_X\le1,\quad \|f_i\|_{X^*}\le1.
 \end{gathered}
\end{equation}
Indeed, starting with $T_0=\sum_i u_i v_i^*$, we omit the zero terms and let
\[
 a:=\max\Big\{1,\sum_i\|u_i\|\|v_i^*\|\Big\},\quad
 x_i:=\frac{u_i}{\|u_i\|},\quad f_i^*:=\frac{v_i^*}{\|v_i^*\|},\quad
 \lambda_i:=\frac{\|u_i\|\|v_i^*\|}{a}.
\]
Then $T:=T_0/a$ satisfies $T^p=a^{-p}T_0^p$ and $\tr_X T=a^{-1}\tr_X T_0$. We may add zero coefficients. We factor $T=DC$ by defining
\[
 Cu:=(\sqrt{\lambda_i}f_i^*u)_i,\quad
 D\alpha:=\sum_i\sqrt{\lambda_i}\alpha_i x_i
 \quad (u\in X,\ \alpha\in\ell_2).
\]
Both maps are contractions. Indeed,
\[
 \|Cu\|_2^2\le\sum_i\lambda_i\|u\|_X^2,\quad
 \sum_i\sqrt{\lambda_i}|\alpha_i|\|x_i\|_X
 \le\Big(\sum_i\lambda_i\Big)^{\frac{1}{2}}\|\alpha\|_2.
\]
We associate with this representation the operator
\begin{equation}\label{eq:matrix}
 A:=CD=\big(\sqrt{\lambda_i\lambda_h}\,f_i^*x_h\big)_{i,h\ge1}
\end{equation}
on $\ell_2$. It is Hilbert--Schmidt since
\[
 \sum_{i,h}|A_{ih}|^2\le\left(\sum_i\lambda_i\right)^2\le1.
\]
In the basis determined by this representation, we define the diagonal sum by
\begin{equation}\label{eq:tau}
 \tau(B):=\sum_i B_{ii}\quad\text{if }\sum_i|B_{ii}|<\infty.
\end{equation}
Since $\sum_i|A_{ii}|=\sum_i\lambda_i|f_i^*x_i|\le1$ and $(CD)^{p+1}=C(DC)^pD$, we have
\begin{equation}\label{eq:bridge}
 \tau(A)=\tr_X T,\quad T^p=0\ \Longrightarrow\ A^{p+1}=CT^pD=0.
\end{equation}
We shall use \eqref{eq:tau} even when we know only that the diagonal is absolutely summable in this particular basis.

\subsection{A trace-class operator associated with \texorpdfstring{$B$}{B}}

The two parts of the decomposition $B=h(B)+g(B)$ serve different purposes. We need $h(B)$ to be trace class and the effect of a finite-rank perturbation on $g(B)$ to be small in trace norm. The choice of $P_B$ is motivated by the nilpotent case. If $A^d=0$ and $V=nA$, the finite sum $G=\sum_{\ell=0}^d V^\ell(V^*)^\ell$ satisfies $VGV^*=G-I$. Thus $G^{-1/2}VG^{1/2}$ is a contraction. Taking $f_A$ to be a function of $G-I$ allows us to use this similarity inside the trace of $f_A V$. We shall also need a local estimate for the change in $h(B)$ under a small Hilbert--Schmidt perturbation.

\begin{lemma}\label{lem:filter}
Fix an integer $d\ge1$, $n>0$ and $H\ge1$. Let $A,B,B',C,C'$ be Hilbert--Schmidt operators on a Hilbert space. For each such $B$, let
\begin{equation}\label{eq:filter}
 \begin{split}
 P_B:=&\sum_{\ell=1}^d n^{2\ell} B^\ell(B^*)^\ell,\\
 f_B:=&P_B(H^2I+P_B)^{-1},\\
 g(B):=&(I-f_B)B,\\
 h(B):=&f_B B.
 \end{split}
\end{equation}
Then $0\le f_B\le I$, and both $f_B$ and $h(B)$ are trace class.
\begin{enumerate}[(i)]
\item For perturbations of finite rank we have
\begin{equation}\label{eq:filter-rank}
 \begin{split}
 \|g(B)\|\le&\frac{H}{2n},\\
 \|g(B)-g(B')\|_1\le&(1+d(d+1))\frac{Hr}{n}
                \quad\text{if }\rank(B-B')\le r.
 \end{split}
\end{equation}
\item If $A^d=0$, then
\begin{equation}\label{eq:filter-trace}
 |\tr h(A)|\le \frac{\tr f_A}{n}
 \le \frac{d(d+1)}{n}\sum_{i\ge 1}
       \min\left\{1,\frac{n^2s_i(A)^2}{H^{\frac{2}{d}}}\right\}.
\end{equation}
\item For $M\ge0$ let
\[
 L_d(M):=\sum_{\ell=1}^d(\ell+1)M^{2\ell-1}.
\]
If $n\max\{\|C\|,\|C'\|\}\le M$, then
\begin{equation}\label{eq:filter-local}
 \begin{split}
  \|h(C)\|_1\le& \frac{nL_d(M)}{H^2}\|C\|_2^2,\\
  \|h(C)-h(C')\|_1
   \le& \frac{nL_d(M)}{H^2}
       (\|C\|_2+\|C'\|_2)\|C-C'\|_2.
 \end{split}
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
Each power $B^\ell$ is Hilbert--Schmidt since $\|B^\ell\|_2\le\|B\|^{\ell-1}\|B\|_2$. Hence
\[
 P_B\ge0,\quad
 \tr P_B=\sum_{\ell=1}^d n^{2\ell}\|B^\ell\|_2^2<\infty.
\]
Applying $0\le t/(H^2+t)\le\min(1,t/H^2)$ to the eigenvalues of $P_B$, we see that $f_B$ is a positive trace-class contraction and $\|h(B)\|_1\le\|f_B\|_1\|B\|$. Since
\[
 I-f_B=H^2(H^2I+P_B)^{-1},\quad n^2BB^*\le P_B,
\]
we obtain
\[
 n^2g(B)g(B)^*\le H^4 P_B(H^2I+P_B)^{-2}\le \frac{H^2}{4}I.
\]
The last inequality follows from $4H^2t\le(H^2+t)^2$ for $t\ge0$. If $\rank(B-B')\le r$, then
\[
 B^\ell-(B')^\ell
 =\sum_{a=0}^{\ell-1} B^a(B-B')(B')^{\ell-1-a}
\]
has rank at most $\ell r$. Using $KK^*-LL^*=(K-L)K^*+L(K-L)^*$ for each pair of powers, we obtain
\[
 \rank(P_B-P_{B'})\le 2r\sum_{\ell=1}^d\ell=d(d+1)r.
\]
The identity
\begin{equation}\label{eq:filter-resolvent}
 f_B-f_{B'}=H^2(H^2I+P_B)^{-1}(P_B-P_{B'})(H^2I+P_{B'})^{-1}
\end{equation}
implies the same rank estimate for $f_B-f_{B'}$. Thus
\[
 g(B)-g(B')=(I-f_B)(B-B')+(f_{B'}-f_B)B'
\]
has rank at most $(1+d(d+1))r$ and norm at most $H/n$. Applying $\|K\|_1\le\rank(K)\|K\|$, we deduce the second inequality in \eqref{eq:filter-rank}.

Suppose now that $A^d=0$.  Let $V:=nA$ and $G:=I+P_A$. Since
\[
 VGV^*=\sum_{\ell=1}^{d+1} V^\ell(V^*)^\ell
       =P_A+V^{d+1}(V^*)^{d+1}=P_A,
\]
we have
\[
 Y:=G^{-\frac{1}{2}}VG^{\frac{1}{2}},\quad
 YY^*=G^{-\frac{1}{2}}P_A G^{-\frac{1}{2}}=I-G^{-1}\le I.
\]
The operator $f_A$ is trace class and commutes with $G^{1/2}$ since both are functions of $P_A$. By cyclicity,
\[
 \tr(f_A Y)=\tr(G^{\frac{1}{2}} f_A G^{-\frac{1}{2}}V)=\tr(f_A V),
 \quad
 n|\tr h(A)|\le\|f_A\|_1\|Y\|\le\tr f_A.
\]
To estimate $\tr f_A$, we remove from the singular value decomposition of $A$ the terms with $s_i(A)>H^{1/d}/n$. Denote the resulting operator by $A_0$. Then
\[
 r:=\rank(A-A_0)=\#\left\{i:s_i(A)>\frac{H^{\frac{1}{d}}}{n}\right\}<\infty,\quad
 n\|A_0\|\le H^{\frac{1}{d}}.
\]
By \eqref{eq:filter-resolvent}, $f_A-f_{A_0}$ has rank at most $d(d+1)r$.  Its norm is at most one because it is the difference of two positive contractions. We make no assumption on the powers of $A_0$. For $1\le\ell\le d$,
\[
 H^{-2}\|(nA_0)^\ell\|_2^2
 \le H^{-2+\frac{2(\ell-1)}{d}}\|nA_0\|_2^2
 \le H^{-\frac{2}{d}}\|nA_0\|_2^2.
\]
Hence
\[
 \tr f_A\le d(d+1)r+\tr f_{A_0}
          \le d(d+1)r+dH^{-\frac{2}{d}}\|nA_0\|_2^2.
\]
The sum on the right of \eqref{eq:filter-trace} is
\[
 \sum_i\min\left\{1,\frac{n^2s_i(A)^2}{H^{\frac{2}{d}}}\right\}
   =r+H^{-\frac{2}{d}}\|nA_0\|_2^2.
\]
This proves \eqref{eq:filter-trace}. Only its first inequality uses nilpotence.

For the local estimates, let $U:=nC$ and $V:=nC'$. Telescoping yields $\|U^\ell-V^\ell\|_2\le\ell M^{\ell-1}\|U-V\|_2$. Using $\|KL^*\|_1\le\|K\|_2\|L\|_2$ and expanding each difference of products, we get
\[
 \|P_C-P_{C'}\|_1
 \le \sum_{\ell=1}^d\ell M^{2\ell-2}
      (\|U\|_2+\|V\|_2)\|U-V\|_2.
\]
Since $\|(H^2I+P_C)^{-1}\|\le H^{-2}$, and likewise for $C'$, it follows from \eqref{eq:filter-resolvent} that
\[
 \|f_C-f_{C'}\|_1\le H^{-2}\|P_C-P_{C'}\|_1.
\]
In addition,
\[
 \|f_C\|_2\le H^{-2}\|P_C\|_2
 \le H^{-2}\sum_{\ell=1}^d M^{2\ell-1}\|U\|_2.
\]
Applying these estimates to
\[
 n(h(C)-h(C'))=f_C(U-V)+(f_C-f_{C'})V,
\]
we get
\begin{align*}
 n\|h(C)-h(C')\|_1
 \le&\|f_C\|_2\|U-V\|_2+M\|f_C-f_{C'}\|_1\\
 \le& H^{-2}L_d(M)(\|U\|_2+\|V\|_2)\|U-V\|_2.
\end{align*}
Substituting $U=nC,\ V=nC'$ and dividing by $n$, we obtain the second inequality in \eqref{eq:filter-local}. The first follows on taking $C'=0$.
\end{proof}

\subsection{Two limits at the same scales}

For positive integers $d,k$ we use \eqref{eq:filter} with the parameters
\begin{equation}\label{eq:filter-scales}
 n:=2^k,\quad H_k:=(1+\log(k+2))^{10d},\quad H:=H_k.
\end{equation}
Let $h_{d,k}$ denote $h$ with these parameters. The choices of $n,H$ will allow us to use the rank and local estimates of Lemma~\ref{lem:filter} at the same scale.

Suppose $T^p=0$ and let $d:=p+1$. By \eqref{eq:bridge} we have $A^d=0$, so by \eqref{eq:filter-trace},
\[
 |\tr h_{d,k}(A)|\le
 \frac{d(d+1)}{n}\sum_i
 \min\left\{1,\frac{n^2s_i(A)^2}{H_k^{\frac{2}{d}}}\right\}.
\]
It suffices to find $k=k(m)$, $m\le k<2m$, such that
\begin{equation}\label{eq:two-limits}
 \tr h_{d,k}(A)\to\tau(A),\quad
 \tr h_{d,k}(A)\to0.
\end{equation}
Indeed, we could then conclude from \eqref{eq:bridge} that $\tr_X T=\tau(A)=0$. For the second limit we shall make the sum in the last estimate, divided by $n$, tend to zero. For the first we shall decompose $A$ and recover its diagonal sum without using $A^d=0$. Both arguments require estimates on the pieces of the decomposition.

\section{Decomposition of the matrix \texorpdfstring{$A$}{A}}\label{sec:split}

Fix the space constructed in Section~\ref{sec:q7body} under \eqref{eq:q7flat}, an arbitrary representation \eqref{eq:normalization} and the matrix $A$ in \eqref{eq:matrix}. We apply Lemma~\ref{lem:blocks} to the block coordinates of $x_i$ and $f_i$. Expanding the two decompositions, we obtain four terms in each pairing $f_i^*x_h$. We estimate the four terms separately.

For a matrix $Z$ with $N_j$ rows and a norm $P$ on $\C^{N_j}$ let
\begin{equation}\label{eq:column}
 \|Z\|_{\ell_2(P)}^2:=\sum_i P(Ze_i)^2.
\end{equation}
Let $x_{i,j}$ and $f_{i,j}$ denote the coordinates of $x_i$ and $f_i$ in $E_j$ and $E_j^*$, respectively.

The next lemma separates the terms involving two sparse vectors from those controlled by these column norms.

\begin{lemma}\label{lem:split}
For the representation in \eqref{eq:normalization}, let
\[
 \mu_j:=\sum_i\lambda_i\big(\|x_{i,j}\|_{E_j}^2+
                              \|f_{i,j}\|_{E_j^*}^2\big).
\]
Then $\sum_j\mu_j\le2$, and the matrix in \eqref{eq:matrix} admits a decomposition
\begin{equation}\label{eq:AB}
 A=R+\sum_{j\ge1} B_j,\quad B_j:=F_j^* U_j S_j.
\end{equation}
Here $S_j,F_j:\ell_2\to\C^{N_j}$ each have at most $K_j$ nonzero entries in each column, and
\begin{equation}\label{eq:cost}
 \|S_j\|_2^2+\|F_j\|_2^2 \le a_j^2\mu_j,\quad
 \rank B_j\le 2^j,\quad \|B_j\|_1\le a_j^2\mu_j,
\end{equation}
\begin{equation}\label{eq:smallB}
 \|B_j\|_2+\sum_i |(B_j)_{ii}| \lesssim \mu_j 2^{-\frac{j}{3}}.
\end{equation}
The implicit constant may depend on the choice of coordinates. The remaining operator $R$ is the sum of a trace-class operator $R_0$ and a series of products,
\begin{equation}\label{eq:oneform}
 R=R_0+\sum_{j,\alpha} c_{j,\alpha} D_{j,\alpha},
 \quad \sum_{j,\alpha}|c_{j,\alpha}|<\infty,
\end{equation}
where there are at most two terms per $j$. Each $D_{j,\alpha}$ is $Y^*Z$ or its adjoint for maps $Y,Z:\ell_2\to\C^{N_j}$ with
\begin{equation}\label{eq:onecost}
 \|Z\|_{\ell_2(M_j)}\le1,\quad \|Y\|_{\ell_2(M_j^*)}\le1.
\end{equation}
Both series converge absolutely in Hilbert--Schmidt norm and in $\ell_1$ on the diagonal. In particular,
\begin{equation}\label{eq:diagonal-split}
 \tau(A)=\tau(R)+\sum_j\tr B_j.
\end{equation}
\end{lemma}

\begin{proof}
By the $\ell_2$-sum norms on $X$ and $X^*$,
\[
 \sum_j\mu_j=\sum_i\lambda_i
       \big(\|x_i\|_X^2+\|f_i\|_{X^*}^2\big)\le2.
\]
For each $i,j$ we apply \eqref{eq:q7decomp} to the normalized block vectors, taking all components to be zero when the corresponding block vanishes. Denote the components by $e_{i,j},s_{i,j}$ and $g_{i,j},t_{i,j}$. We multiply the two decompositions by the respective factors
\[
 \beta_i:=\sqrt{\lambda_i}\|x_{i,j}\|_{E_j},\quad
 \gamma_i:=\sqrt{\lambda_i}\|f_{i,j}\|_{E_j^*},\quad
 \sum_i(\beta_i^2+\gamma_i^2)=\mu_j
\]
with $j$ fixed. We define the four matrices by their columns
\begin{align*}
 P_je_i:=&\beta_i e_{i,j},& S_je_i:=&\beta_i a_j s_{i,j},\\
 G_je_i:=&\gamma_i g_{i,j},& F_je_i:=&\gamma_i a_j t_{i,j}.
\end{align*}
The block contribution to $A$ is
\[
 (G_j+U_j^*F_j)^*(P_j+S_j)
 =G_j^*P_j+G_j^*S_j+F_j^*U_jP_j+F_j^*U_jS_j.
\]
We collect the first terms into a single trace-class operator. By \eqref{eq:hs-product},
\[
 R_0:=\sum_jG_j^*P_j,\quad
 \sum_j\|G_j^*P_j\|_1
 \le\frac{1}{2}\sum_j(\|G_j\|_2^2+\|P_j\|_2^2)
 \le\frac{1}{2}\sum_j\mu_j\le1.
\]
To handle the two mixed terms, we use the column estimates that follow from \eqref{eq:q7decomp}. We have
\[
 \|S_j\|_{\ell_2(M_j)},\ \|F_j\|_{\ell_2(M_j)}
 \le a_j\sqrt{\mu_j},\quad
 \|G_j\|_{\ell_2(M_j^*)},\ \|U_jP_j\|_{\ell_2(M_j^*)}
 \le \frac{2\sqrt{\mu_j}}{a_j}.
\]
For $\mu_j>0$, take
\[
 (Y,Z):=\left(\frac{a_j G_j}{2\sqrt{\mu_j}},
                 \frac{S_j}{a_j\sqrt{\mu_j}}\right)
 \quad\text{or}\quad
 \left(\frac{a_j U_jP_j}{2\sqrt{\mu_j}},
                 \frac{F_j}{a_j\sqrt{\mu_j}}\right).
\]
Then $G_j^*S_j=2\mu_jY^*Z$ for the first pair and $F_j^*U_jP_j=2\mu_jZ^*Y$ for the second. Thus we obtain \eqref{eq:oneform}, with $\sum_{j,\alpha}|c_{j,\alpha}| \le4\sum_j\mu_j$. Under \eqref{eq:onecost}, we apply duality to each entry to obtain
\begin{equation}\label{eq:pair-diagonal}
 \begin{split}
 \sum_{i,h}|(Y^*Z)_{ih}|^2
 \le&\sum_i M_j^*(Ye_i)^2\sum_h M_j(Ze_h)^2\le1,\\
 \sum_i|(Y^*Z)_{ii}|
 \le&\sum_i M_j^*(Ye_i)M_j(Ze_i)\le1.
 \end{split}
\end{equation}
The last inequality follows from Cauchy--Schwarz. It remains to estimate the last term $B_j$. Its rank is at most $N_j$ and the columns of both factors have the required supports by \eqref{eq:q7decomp}. Since $\|\cdot\|_2\le M_j$ on vectors,
\[
 2\|B_j\|_1\le 2\|F_j\|_2\|S_j\|_2
 \le\|F_j\|_2^2+\|S_j\|_2^2
 \le a_j^2\sum_i(\beta_i^2+\gamma_i^2)=a_j^2\mu_j.
\]
This proves \eqref{eq:cost}. Using the supports, we also have
\[
 |(B_j)_{ih}|\le K_j\max_{r,s}|(U_j)_{rs}|\,
                  \|F_je_i\|_2\|S_je_h\|_2.
\]
Summing squares over $i,h$, and applying Cauchy--Schwarz on the diagonal, we obtain
\begin{align*}
 \|B_j\|_2+\sum_i|(B_j)_{ii}|
 \le& 2K_j\max_{r,s}|(U_j)_{rs}|\|F_j\|_2\|S_j\|_2\\
 \lesssim& \mu_j a_j^2 K_j\sqrt{\frac{j}{2^j}}
 \lesssim \mu_j 2^{-\frac{j}{3}}.
\end{align*}
In the last step we used $\log_2(a_j^2K_j\sqrt j)=o(j)$. The constants absorb the finitely many exceptional indices in \eqref{eq:q7flat}. Since $\sum_i|B_{ii}|\le\|B\|_1$ for every trace-class operator $B$, the series converge absolutely in both senses claimed. The block expansions agree with $A$ entry by entry. Summing along the diagonal, we obtain $\tau(A)=\tau(R)+\sum_j\tr B_j$.
\end{proof}

For $R$ we use the column estimates of Section~\ref{sec:cut} to recover its diagonal sum in Section~\ref{sec:one}. For the terms $B_j$, we need the support restrictions on the columns of the two matrices in the lemma. In Section~\ref{sec:random} we exploit these restrictions to obtain an estimate uniform over all admissible choices of the columns.

\section{Two estimates for matrices with symmetric column norms}\label{sec:cut}

The column norm in \eqref{eq:column}, used in \eqref{eq:onecost}, depends on the choice of basis in the domain. We first estimate this norm after right multiplication by a contraction of finite rank. The bound depends on the rank. For a sufficiently smooth function of $|S|$ we obtain an absolute bound.

The comparison of row norms and singular values in the proof is motivated by \cite[Lemmas~3.1 and~3.5]{TSC}. Here we use the tails of the individual columns to control the error in replacing a function of $|S|$ by a diagonal multiplier on the rows.

Let $N:=N_j$. In this section $d,p$ may be positive integers or $\infty$, with $\ell_2^\infty:=\ell_2(\mathbb N)$. Let $J:=j^\theta$, where $j\ge1$, $\theta=1/6$, and define
\begin{equation}\label{eq:weight-functions}
  w_j(t):=\left(1+\frac{t}{J}\right)^b,\quad w(t):=w_j(t)^2,\quad b=\frac{3}{4},\quad t\ge0.
\end{equation}
We shall also use these functions in Section~\ref{sec:one}. For a fixed block $j$, $w_j(\ell)=w_\ell$ in the notation of Section~\ref{sec:q7body}. For $r\in I_\ell$,
\[
 w_\ell\le w_j(\log_2 r)\le w_j(\ell+1)\le 2^b w_\ell.
\]
By Lemma~\ref{lem:norm} and \eqref{eq:q7norm},
\begin{equation}\label{eq:continuous-norm}
  M_j(x)^2\asymp
  \sum_{r=1}^N w(\log_2 r)(x_r^\downarrow)^2,
\end{equation}
where $x^\downarrow$ is the decreasing rearrangement of the moduli of the coordinates.

With this description of the norm, we can state the two estimates.

\begin{lemma}\label{lem:smooth}
Let $S:\ell_2^d\to\C^N$ satisfy $a:=\|S\|_{\ell_2(M_j)}\le1$, and let $m\ge1$. Define the row lengths and the projection onto the small rows by
\[
 \rho_r:=\|S^*e_r\|_2,\quad
 D_{\mathrm{small}}e_r:=\mathbf 1_{\{\rho_r^2\le 2^{-16m}\}}e_r
 \quad (1\le r\le N).
\]
\begin{enumerate}[(i)]
\item For every contraction $Q:\ell_2^p\to\ell_2^d$ of rank at most $2^{3m}$, we have
\begin{equation}\label{eq:smooth-direct}
  \|SQ\|_{\ell_2(M_j)}\lesssim a w_j(m),\quad
  \|D_{\mathrm{small}}SQ\|_{\ell_2(M_j)}\lesssim 1.
\end{equation}
\item Suppose that $\phi:[0,\infty)\to\C$ satisfies
\[
 |\phi(s)|\le1\quad(s\ge0),\quad
 \phi(s)=0\quad(s^2\le2^{-2m})
\]
and that the function
\[
 t\mapsto\phi\big(2^{-\frac{t}{2}}\big)
\]
is $1/m$-Lipschitz on $\mathbb R$. Then
\begin{equation}\label{eq:smooth-cutoff}
  \|S\phi(|S|)\|_{\ell_2(M_j)}\lesssim a.
\end{equation}
\end{enumerate}
All constants are independent of $j,m,d,p,N$.
\end{lemma}

For example, for any $m\ge1$ we may take $\phi(0)=0$ and
\[
 \phi(s)=\min\{1,\max\{0,2+m^{-1}\log_2(s^2)\}\}
       \quad(s>0).
\]
The proof of the diagonal sum estimate will use a complex-valued cutoff with the same Lipschitz constant.

\begin{proof}
We first estimate the tails of the columns after multiplication by a contraction of small rank. For the smooth cutoff we shall combine this estimate with an approximation by a row multiplier. There are finitely many rows. Tonelli's theorem allows countably many columns in all the sums of nonnegative terms below. For a Hilbert--Schmidt matrix $U$ with $N$ rows, let
\[
  A_U(t):=\sum_i\sum_{r>2^t} ((Ue_i)^\downarrow_r)^2,\quad t\ge0.
\]
This is the squared Hilbert--Schmidt error of retaining the largest $\lfloor 2^t\rfloor$ entries in each column, with arbitrary tie breaking. Substituting the identity $w(\log_2 r)=1+\int_0^{\log_2 r}dw(t)$ into \eqref{eq:continuous-norm} and interchanging the sum and the integral, we obtain
\begin{equation}\label{eq:smooth-layer}
  \|U\|_{\ell_2(M_j)}^2
  \asymp\|U\|_{\HS}^2+\int_0^\infty A_U(t)\,dw(t).
\end{equation}
We have $\|S\|_{\HS}\le a$ since $\|x\|_2\le M_j(x)$. The function $A_S$ is nonincreasing, so
\[
 A_S(t)w(t)\le\|S\|_{\HS}^2+\int_0^t A_S(u)\,dw(u)
             \lesssim a^2.
\]
Also $w'(u)=(2b/J)(1+u/J)^{2b-1}$ by \eqref{eq:weight-functions}. Thus
\[
 \int_0^\infty A_S\left(\frac{t}{2}\right)\,dw(t)
 =\int_0^\infty A_S(u)\,2w'(2u)\,du
 \lesssim\int_0^\infty A_S(u)\,dw(u)\lesssim a^2.
\]
We use the decomposition $S=P_t+R_t$, where $P_t$ retains the largest $\lfloor 2^{t/2}\rfloor$ entries in each column. Then $\|R_t\|_{\HS}^2=A_S(t/2)$. If $D_0$ keeps any set of rows with $\rho_r\le h$, then
\begin{equation}\label{eq:smooth-sparse}
  \|D_0 P_t\|_{2\to2}^2\le2^{\frac{t}{2}}h^2.
\end{equation}
Indeed, by Cauchy--Schwarz on each retained row,
\[
 \|D_0P_tx\|_2^2
 \le h^2\sum_{r:D_0e_r=e_r}\ \sum_{i:(P_t)_{ri}\ne0}|x_i|^2
 \le h^2\lfloor 2^{\frac{t}{2}}\rfloor\|x\|_2^2.
\]
The last step uses the number of retained entries in each column.

Consider any contraction $Q$ satisfying $\|Q\|_{\HS}^2\lesssim 2^{3m}$. This includes every contraction satisfying the rank condition in \eqref{eq:smooth-direct}. For $t\ge12m$ let $D_t$ keep the rows outside the $\lfloor 2^t\rfloor$ largest $\rho_r$, taking $D_t=0$ if all rows are among them. For each remaining row,
\[
 (\lfloor2^t\rfloor+1)\rho_r^2\le\sum_h\rho_h^2
     =\|S\|_{\HS}^2.
\]
The matrix $(I-D_t)SQ$ retains at most $\lfloor2^t\rfloor$ entries in each column. Keeping the largest entries in modulus minimizes the error in each column. Hence, by \eqref{eq:smooth-sparse},
\begin{equation}\label{eq:smooth-high}
 \begin{split}
  A_{SQ}(t)\le&\|D_t SQ\|_{\HS}^2\\
   \le&2\|D_t P_t\|_{2\to2}^2\|Q\|_{\HS}^2+
       2\|R_t\|_{\HS}^2\\
   \lesssim& 2^{3m-\frac{t}{2}}a^2+A_S\left(\frac{t}{2}\right)
    \le 2^{-\frac{t}{4}}a^2+A_S\left(\frac{t}{2}\right).
 \end{split}
\end{equation}
Here $3m\le t/4$. The integral on $[12m,\infty)$ is $O(a^2)$ because $w'(t)\lesssim1+t$ uniformly in $J\ge1$. For every coordinate projection $D_0$, including the identity,
\[
 A_{D_0SQ}(t)\le
 \begin{cases}
 \|D_0SQ\|_{\HS}^2 & (0\le t<12m),\\
 A_{SQ}(t)& (t\ge12m).
 \end{cases}
\]
Substituting in \eqref{eq:smooth-layer} and using $w(12m)\le12^{2b}w(m)$, we get
\[
  \|D_0 SQ\|_{\ell_2(M_j)}^2
  \lesssim a^2+w(m)\|D_0 SQ\|_{\HS}^2.
\]
For the identity projection, use $\|SQ\|_{\HS}\le\|S\|_{\HS}$. For the projection onto the small rows, we apply \eqref{eq:smooth-sparse} with $t=8m$ and $h^2=2^{-16m}$ to obtain
\[
  \|D_{\mathrm{small}}SQ\|_{\HS}^2
  \lesssim 2^{4m-16m+3m}+A_S(4m)
  \lesssim 2^{-9m}+\frac{a^2}{w(m)}.
\]
As $2^{-9m}w(m)\lesssim1$, this proves \eqref{eq:smooth-direct}.

We next turn to \eqref{eq:smooth-cutoff}. Left multiplication by a diagonal contraction does not increase the column norm. We compare the cutoff with such a contraction by estimating the mass of the pairs $(r,k)$ for which the row norm $\rho_r$ and the singular value $s_k$ differ by a large factor, as in \cite[Lemma~3.1]{TSC}. Take a singular value decomposition $S=\sum_k s_k u_k v_k^*$ over the positive singular values. Let
\[
 \mu(r,k):=s_k^2|u_k(r)|^2,\quad
 \rho_r^2=\sum_k\mu(r,k),\quad \sum_r\mu(r,k)=s_k^2.
\]
For $\mu(r,k)>0$ define
\[
  L(r,k):=\left|\log_2\!\left(\frac{s_k^2}{\rho_r^2}\right)\right|.
\]
The total mass is $\|S\|_{\HS}^2$. For $t\ge0$, we deduce from Bessel's inequality that
\[
 \mu\{\rho_r^2>2^ts_k^2\}
 \le2^{-t}\sum_r\rho_r^2\sum_k|u_k(r)|^2
 \le2^{-t}\|S\|_{\HS}^2.
\]
To estimate the mass where the singular value is larger, let $F_k$ keep the rows with $\rho_r^2<2^{-t}s_k^2$. By \eqref{eq:smooth-sparse} with $h=2^{-t/2}s_k$ and orthonormality of the $v_k$,
\[
 \|F_kP_tv_k\|_2^2\le2^{-\frac{t}{2}}s_k^2,\quad
 \sum_k\|R_tv_k\|_2^2\le\|R_t\|_{\HS}^2=A_S\left(\frac{t}{2}\right).
\]
Consequently,
\begin{align*}
  \mu\{s_k^2>2^t\rho_r^2\}
    =&\sum_k\|F_k S v_k\|_2^2\\
    \le&2\sum_k\big(2^{-\frac{t}{2}}s_k^2+\|R_t v_k\|_2^2\big)\\
    \le&2^{1-\frac{t}{2}}\|S\|_{\HS}^2+2A_S\left(\frac{t}{2}\right).
\end{align*}
Combining the preceding estimates and integrating, we obtain
\[
  \sum_{r,k}\mu(r,k)w(L(r,k))
  =\|S\|_{\HS}^2+\int_0^\infty\mu\{L>t\}\,dw(t)
  \lesssim a^2.
\]
We now compare the two multipliers, as in the proof of \cite[Lemma~3.5]{TSC}.

Let
\[
 H:=\phi(|S|),\quad T:=SH,\quad D:=\diag(\phi(\rho_r)).
\]
For $0\le u\le m$ we have
\[
 \left(\frac{u}{m}\right)^2\le\left(\frac{J+u}{J+m}\right)^2\le \frac{w(u)}{w(m)},
\]
since $b\le1$. For $u\ge m$ the last ratio is at least one. Applying the Lipschitz condition at $-\log_2 s_k^2$ and $-\log_2\rho_r^2$, we obtain
\[
 |\phi(s_k)-\phi(\rho_r)|\le\min\left\{2,\frac{L(r,k)}{m}\right\}
 \quad\text{if }\mu(r,k)>0.
\]
It follows that
\begin{equation}\label{eq:smooth-row}
 \begin{split}
  \|T-DS\|_{\HS}^2
   =&\sum_{r,k}\mu(r,k)|\phi(s_k)-\phi(\rho_r)|^2\\
   \le&4\sum_{r,k}\mu(r,k)\min\left\{1,\left(\frac{L(r,k)}{m}\right)^2\right\}
    \lesssim \frac{a^2}{w(m)}.
 \end{split}
\end{equation}
Terms with zero mass are omitted. The equality follows by computing the Hilbert--Schmidt norm on the $v_k$ and observing that both operators vanish on $\ker S$.

For $0\le t\le12m$, we approximate $T$ by applying $D$ to the columnwise truncation of $S$ at $\lfloor 2^t\rfloor$ entries. Then
\[
  A_T(t)\le2 A_S(t)+2\|T-DS\|_{\HS}^2.
\]
By \eqref{eq:smooth-row} the integral on this interval is at most
\[
 2\int_0^\infty A_S(t)\,dw(t)+
 2w(12m)\|T-DS\|_{\HS}^2\lesssim a^2.
\]
Finally, $H$ is a contraction, and by the support condition,
\[
 \|H\|_{\HS}^2\le\rank H
 \le\#\{k:s_k^2>2^{-2m}\}
 \le2^{2m}\|S\|_{\HS}^2\le2^{3m}.
\]
Thus \eqref{eq:smooth-high} applies to $Q=H$ on the remaining interval. Together with $\|T\|_{\HS}\le\|S\|_{\HS}$, this proves \eqref{eq:smooth-cutoff} by \eqref{eq:smooth-layer}.
\end{proof}

\section{The diagonal sum of \texorpdfstring{$R$}{R}}\label{sec:one}

If $R$ is trace class, its truncations $R_{[n]}$ in \eqref{eq:svd} converge in trace norm to $R$. For the operator $R$ in Lemma~\ref{lem:split} we shall recover the diagonal sum by averaging. For each operator under consideration we fix a singular value decomposition once and for all. To estimate the partial sums of the singular values, let
\[
 \mathcal K_n(R):=\sum_{i=1}^n s_i(R)\quad(n\ge1).
\]
The following estimate for the partial sums will allow us to recover the diagonal sum in the mean.
\begin{lemma}\label{lem:one}
Suppose $R$ is as in Lemma~\ref{lem:split}, with $R_0$ trace class and at most two terms for each $j$ in \eqref{eq:oneform}--\eqref{eq:onecost}.
\begin{enumerate}[(i)]
\item For every integer $n\ge1$, we have
\begin{equation}\label{eq:kyfan}
 \mathcal K_n(R)\lesssim (1+\log n)^b.
\end{equation}
The constant in \eqref{eq:kyfan} may depend on the representation of $R$.
\item As $m\to\infty$ through the integers,
\begin{equation}\label{eq:oneavg}
 \frac{1}{m}\sum_{k=m}^{2m-1}|\tr R_{[2^k]}-\tau(R)|\to0.
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}[Proof of \eqref{eq:kyfan}]
If $Y,Z$ satisfy \eqref{eq:onecost} and $Q$ is a contraction of rank at most $n$, then
\[
 |\tr(Y^*ZQ)|\le \sum_i M_j^*(Ye_i)M_j(ZQe_i)
 \le\|ZQ\|_{\ell_2(M_j)}\lesssim (1+\log n)^b
\]
by Cauchy--Schwarz and \eqref{eq:smooth-direct} in Lemma~\ref{lem:smooth} with $m=\lceil\log_2(2n)\rceil$. For $Z^*Y$, we use cyclicity to obtain
\[
 \tr(Z^*YQ)=\overline{\tr(Y^*ZQ^*)}.
\]
The same estimate applies to $Q^*$. We may sum over \eqref{eq:oneform}, since $\sum_{j,\alpha}|c_{j,\alpha}|<\infty$ and
\[
 |\tr(R_0Q)|\le\|R_0\|_1,\quad
 |\tr(BQ)|\le\|B\|_2\|Q\|_2\le\sqrt n\,\|B\|_2.
\]
To recover the partial sum from this trace, we use the fixed singular value decomposition of $R$ and choose the contraction as follows.
\[
 R=\sum_{i:s_i>0}s_i u_i v_i^*,\quad
 Q:=\sum_{\substack{i\le n\\s_i>0}} v_i u_i^*.
\]
This is a contraction of rank at most $n$ and $\tr(RQ)=\sum_{i=1}^n s_i(R)$, which proves \eqref{eq:kyfan}.
\end{proof}

\subsection{A common projection}

To prove \eqref{eq:oneavg}, we enlarge the span of the first $2^k$ right singular vectors of $R$. We can increase the dimension by a factor polynomial in $m$ while keeping the average change in the trace small. This allows us to use a common projection for many terms in \eqref{eq:oneform}.

For a sufficiently large integer $m$ let
\begin{equation}\label{eq:average}
 \av_k a_k:=\frac{1}{m}\sum_{k=m}^{2m-1}a_k,\quad
 n:=2^k\quad(m\le k<2m).
\end{equation}
We include projections for the blocks with $j\le m^7$. Their total rank is $O(m^7n)$, so each singular value occurs at most $O(\log m)$ times in the average below. For $j>m^7$ we can use \eqref{eq:smooth-direct} directly, since
\[
 w_j(m)=\left(1+\frac{m}{j^\theta}\right)^b\le(1+m^{-\frac{1}{6}})^b\le2^b.
\]

For each occurrence of $Y^*Z$ or $Z^*Y$ in \eqref{eq:oneform}, let
\begin{equation}\label{eq:pair-projection}
 Q_k(Z):=\mathbf 1_{(2^{-k},\infty)}(|Z|^2).
\end{equation}
This is the orthogonal projection onto the span of the right singular vectors of $Z$ with squared singular value greater than $2^{-k}$. Let $\mathcal E_n(B)$ denote the span of the first $n$ right singular vectors in \eqref{eq:svd}, omitting the zero singular values. Define $P_{m,k}$ to be the orthogonal projection with range
\[
 \operatorname{ran}P_{m,k}:=\mathcal E_n(R)+\mathcal E_n(R_0)
   +\sum_{\substack{(j,\alpha)\\ j\le m^7}}
       \operatorname{ran} Q_k(Z_{j,\alpha}),
\]
where $Z_{j,\alpha}$ denotes the factor $Z$ of $D_{j,\alpha}$ in Lemma~\ref{lem:split}. By \eqref{eq:onecost},
\[
 \rank Q_k(Z)\le 2^k\|Z\|_2^2
       \le 2^k\|Z\|_{\ell_2(M_j)}^2\le n.
\]
There are at most two terms for each $j$. Thus
\begin{equation}\label{eq:projector-size}
 \rank P_{m,k}\le (2+2m^7)n\le 2^{3m}.
\end{equation}
Let $P_k:=P_{m,k}$ for the moment. We have $R_{[n]}P_k=R_{[n]}$, and consequently
\begin{align*}
 |\tr(RP_k)-\tr R_{[n]}|
 \le& \|(R-R_{[n]})P_k\|_1\\
 \le&\sum_{n<i\le (3+2m^7)n}s_i(R).
\end{align*}
Indeed, by \eqref{eq:ideal},
\[
 s_i((R-R_{[n]})P_k)\le s_i(R-R_{[n]})=s_{n+i}(R).
\]
The product has rank at most $\rank P_k$. A fixed $i$ occurs in the upper estimate for the trace difference only when
\[
 \log_2 i-\log_2(3+2m^7)\le k<\log_2 i.
\]
There are at most $1+\log_2(3+2m^7)$ such integers and $(3+2m^7)2^{2m}\le2^{3m}$ for large $m$. Hence
\begin{equation}\label{eq:projection-change}
 \av_k|\tr(RP_k)-\tr R_{[2^k]}|
 \lesssim \frac{\log m}{m}\mathcal K_{2^{3m}}(R)
 \lesssim m^{b-1}\log m=o(1),
\end{equation}
where the last estimate follows from \eqref{eq:kyfan}.

\subsection{An estimate for a single pair}

It remains to compare $\tr(RP_k)$ with $\tau(R)$. To pass to the limit in the series \eqref{eq:oneform}, we need an estimate independent of the pair of factors.

\begin{lemma}\label{lem:pair}
Let $m$ be sufficiently large and use the projections $P_k=P_{m,k}$ just defined. For every pair $Y,Z$ in \eqref{eq:oneform} satisfying \eqref{eq:onecost}, we have
\begin{equation}\label{eq:oneuniform}
 \av_k|\tr(Y^*ZP_k)|=\av_k|\tr(Z^*YP_k)|\lesssim1.
\end{equation}
The constant is independent of $m,j$ and of the pair.
\end{lemma}

\begin{proof}
It suffices to estimate the first average. Indeed, by \eqref{eq:cyclic} and $P_k=P_k^*$,
\[
 \tr(Z^*YP_k)=\overline{\tr(Y^*ZP_k)}.
\]
For $j>m^7$, we use \eqref{eq:projector-size} and \eqref{eq:smooth-direct} to obtain
\[
 |\tr(Y^*ZP_k)|\le \|ZP_k\|_{\ell_2(M_j)}
 \lesssim \left(1+\frac{m}{j^\theta}\right)^b\le (1+m^{-\frac{1}{6}})^b.
\]
Suppose $j\le m^7$. Let $Q_k:=Q_k(Z)$ as in \eqref{eq:pair-projection}. By construction,
\[
 P_kQ_k=Q_kP_k=Q_k.
\]
Thus $V_k:=P_k-Q_k$ is an orthogonal projection. We use the smooth cutoff estimate to handle the average involving $Q_k$. The contribution of $V_k$ requires the estimate for small rows.

We first prove \eqref{eq:oneuniform} with $Q_k$ in place of $P_k$. Let $z_k:=\tr(Y^*ZQ_k)$ and choose $c_k:=\overline{z_k}/|z_k|$ when $z_k\ne0$ and $c_k:=1$ otherwise. To compare the discrete average with a smooth cutoff, define
\begin{align*}
 \psi(s):=&\frac{1}{m}\sum_{k=m}^{2m-1}c_k\mathbf 1_{\{s^2>2^{-k}\}},\\
 \phi(s):=&\frac{1}{m}\int_m^{2m}c_{\lfloor u\rfloor}
                            \mathbf 1_{\{s^2>2^{-u}\}}\,du,
\end{align*}
where we may take $c_{2m}:=0$. Then $\av_k |z_k|=\tr(Y^*Z\psi(|Z|))$. The reason for introducing $\phi$ is that
\[
 \phi(2^{-\frac{t}{2}})=\frac{1}{m}\int_{[m,2m]\cap(t,\infty)}
                          c_{\lfloor u\rfloor}\,du
\]
is $1/m$-Lipschitz in $t$, regardless of the choice of phases. For $s>0$ the indicator in the integral changes at $t=-\log_2 s^2$. Its value at $k$ agrees with its value almost everywhere on $[k,k+1)$ unless $k\le t<k+1$. Thus $\|\psi-\phi\|_\infty\le1/m$. Both functions have modulus at most one and vanish for $s^2\le2^{-2m}$. In particular,
\[
 W:=m(\psi-\phi)(|Z|),\quad
 \|W\|\le1,\quad \rank W\le2^{2m}\|Z\|_2^2\le2^{2m}.
\]
Applying \eqref{eq:smooth-cutoff} to $\phi$ and \eqref{eq:smooth-direct} to $W$, we obtain
\begin{align*}
 \av_k|z_k|\le& \|Z\psi(|Z|)\|_{\ell_2(M_j)}\\
 \le&\|Z\phi(|Z|)\|_{\ell_2(M_j)}
        +m^{-1}\|ZW\|_{\ell_2(M_j)}\\
 \lesssim& 1+m^{-1}w_j(m)\lesssim1,
\end{align*}
since $w_j(m)\le (1+m)^b$ and $b<1$.

It remains to estimate $\tr(Y^*ZV_k)$. Let $D$ project onto the coordinates $r$ with $\|Z^*e_r\|_2^2\le2^{-16m}$. Since $\rank V_k\le\rank P_k\le2^{3m}$, we deduce from the second estimate in \eqref{eq:smooth-direct} that
\[
 |\tr(Y^*DZV_k)|\le\|DZV_k\|_{\ell_2(M_j)}\lesssim1.
\]
There are at most $2^{16m}$ coordinates left, since $\sum_r\|Z^*e_r\|_2^2\le1$. For $y$ supported on these coordinates the nonzero entries of the decreasing rearrangement lie in groups with $\ell\le16m$. Thus
\[
 M_j^*(y)^2
 \ge w_j(16m)^{-2}\sum_{r\le\min(N_j,2^{16m})}(y_r^\downarrow)^2
 =w_j(16m)^{-2}\|y\|_2^2.
\]
Applying this to the columns of $Y_0:=(I-D)Y$ and using contractivity of $I-D$ for $M_j^*$, we get
\[
             \|Y_0\|_2\le w_j(16m)\|Y\|_{\ell_2(M_j^*)}
                         \lesssim m^b.
\]
The same matrix $Y_0$ occurs for every $k$ in the average.

Since $Q_kV_k=0$, we have $ZV_k=(Z_k^-+Z_k^0)V_k$, where $Z_k^-$ and $Z_k^0$ are the sums of the singular terms of $Z$ for which, respectively,
\[
 s^2\le 2^{-k}m^{-30},\quad
                2^{-k}m^{-30}<s^2\le 2^{-k}.
\]
By \eqref{eq:projector-size},
\[
 |\tr(Y_0^* Z_k^-V_k)|\le \|Y_0\|_2\|Z_k^-\|\sqrt{\rank P_k}
        \lesssim m^b 2^{-\frac{k}{2}}m^{-15}(m^7 2^k)^{\frac{1}{2}}=o(1).
\]
Let $L_k$ be the orthogonal projection onto the span of the left singular vectors occurring in $Z_k^0$. For a fixed $s>0$, the condition in the second interval is equivalent to
\[
 -\log_2 s^2-30\log_2 m<k\le-\log_2 s^2.
\]
Using a fixed singular value decomposition of $Z$, we obtain
\[
 \sum_k L_k\le (1+30\log_2 m)I,\quad
 \sum_k\|Z_k^0\|_2^2\le (1+30\log_2 m)\|Z\|_2^2.
\]
Since $L_kZ_k^0=Z_k^0$, we obtain by Cauchy--Schwarz
\begin{align*}
 \av_k|\tr(Y_0^*Z_k^0V_k)|
 \le&\frac{1}{m}\left(\sum_k\|L_kY_0\|_2^2\right)^{\frac{1}{2}}
             \left(\sum_k\|Z_k^0\|_2^2\right)^{\frac{1}{2}}\\
 \lesssim& m^{b-1}\log m=o(1).
\end{align*}
This proves \eqref{eq:oneuniform}, since
\[
 \tr(Y^*ZP_k)
 =z_k+\tr(Y^*DZV_k)+\tr(Y_0^*Z_k^-V_k)+\tr(Y_0^*Z_k^0V_k).
\]
\end{proof}

\begin{proof}[Completion of the proof of Lemma~\ref{lem:one}]
For each term in \eqref{eq:oneform} let
\[
 e_{j,\alpha}(m):=\av_k
  |\tr(D_{j,\alpha}P_{m,k})-\tr D_{j,\alpha}|.
\]
By \eqref{eq:pair-diagonal}, $|\tr D_{j,\alpha}|\le1$ for both $Y^*Z$ and its adjoint. Together with Lemma~\ref{lem:pair}, this yields an absolute upper bound for all the errors. For each fixed $j,\alpha$ the error eventually vanishes. Indeed, $Z$ has finite rank, so eventually $j\le m^7$ and every positive squared singular value of $Z$ exceeds $2^{-m}$. Thus $ZP_{m,k}=Z$ throughout the range of summation. In particular,
\begin{align*}
 \tr(Y^*ZP_{m,k})=&\tr(Y^*Z),\\
 \tr(Z^*YP_{m,k})=&\overline{\tr(Y^*ZP_{m,k})}=\tr(Z^*Y).
\end{align*}
For $R_0$ we have $(R_0)_{[n]}(I-P_{m,k})=0$, whence
\[
 \|R_0(I-P_{m,k})\|_1
 \le\|R_0-(R_0)_{[n]}\|_1
 =\sum_{i>n}s_i(R_0)\le\sum_{i>2^m}s_i(R_0).
\]
For fixed $m,k$, right multiplication by $P_{m,k}$ turns the Hilbert--Schmidt series in \eqref{eq:oneform} into a series converging in trace norm, since $\|BP_{m,k}\|_1\le\sqrt{\rank P_{m,k}}\,\|B\|_2$. We may therefore take traces term by term and obtain
\[
 \tr(RP_{m,k})=\tr(R_0P_{m,k})+
   \sum_{j,\alpha}c_{j,\alpha}\tr(D_{j,\alpha}P_{m,k}).
\]
On the other hand, by absolute convergence of the diagonal sums,
\[
 \tau(R)=\tr R_0+\sum_{j,\alpha}c_{j,\alpha}\tr D_{j,\alpha}.
\]
Subtracting the two identities, taking absolute values and averaging, we obtain
\[
 \av_k|\tr(RP_{m,k})-\tau(R)|
 \le\sum_{i>2^m}s_i(R_0)+
       \sum_{j,\alpha}|c_{j,\alpha}|e_{j,\alpha}(m)\to0
\]
by dominated convergence with summable majorant $C|c_{j,\alpha}|$. Together with \eqref{eq:projection-change}, this proves \eqref{eq:oneavg}.
\end{proof}

\section{The random changes of coordinates}\label{sec:random}

We now choose the unitaries in \eqref{eq:q7flat}. In addition to the estimate for the matrix entries, we need an estimate for the terms $F_j^*U_jS_j$ of Lemma~\ref{lem:split}. The unitaries must be fixed before we choose the nuclear representation, so we need an estimate uniform over all such representations.

\subsection{Concentration on a product of unitary groups}

We choose the unitaries $W_j$ independently according to Haar probability measure on the unitary groups of orders $N_j$. Thus, for any fixed unitaries $D_j$ of the respective orders,
\[
 (D_jW_j)_j\ \stackrel{\mathrm{law}}{=}\ (W_j)_j\ \stackrel{\mathrm{law}}{=}\ (W_jD_j)_j.
\]
For a nonempty finite index set $I$, let $F$ be a complex-valued $L$-Lipschitz function ($L>0$) of $W:=(W_j)_{j\in I}$ for the metric
\[
 \dist(W,\widehat W):=
          \left(\sum_{j\in I}\|W_j-\widehat W_j\|_2^2\right)^{\frac{1}{2}}.
\]
Let $N_{\min}$ denote the smallest of these orders. For every $L>0$ and every real-valued function $G$ with Lipschitz constant at most $L$, it follows from \cite[Corollary~17, p.~12]{MM} that
\[
 \prob\{G-\E G\ge s\}\le
      \exp\!\left(-\frac{N_{\min}s^2}{12L^2}\right)\quad(s>0).
\]
If $|F-\E F|>t>0$, one of $G=\pm\Re F,\pm\Im F$ satisfies $G-\E G>t/\sqrt2$. Each has Lipschitz constant at most $L$. Summing the four estimates yields
\begin{equation}\label{eq:concentration}
 \prob\{|F-\E F|>t\}\le 4\exp\!\left(-\frac{N_{\min}t^2}{24 L^2}\right),
\end{equation}
for every $t>0$.

Since each $N_j$ is even,
\[
 D_j:=\diag(1,-1,1,-1,\ldots),\quad
 D_jC_jD_j^*=-C_j.
\]
Replacing $W_j$ by $W_jD_j$ shows that $(U_j)_j$ and $(-U_j)_j$ have the same law. In particular, every entry of $U_j$ has mean zero. Since
\[
 \|W_jC_jW_j^*-\widehat W_jC_j\widehat W_j^*\|_2
              \le 2\|W_j-\widehat W_j\|_2,
\]
each entry is $2$-Lipschitz. Applying \eqref{eq:concentration} to each entry and using the union bound, we obtain
\[
 \prob\left\{\max_{r,s}|(U_j)_{rs}|>c\sqrt{\frac{j}{N_j}}\right\}
 \le 4\cdot2^{2j}\exp\!\left(-\frac{c^2j}{96}\right).
\]
For $c^2>192\log 2$, the series of these probabilities converges. By the first Borel--Cantelli lemma, \eqref{eq:q7flat} holds almost surely.

In Section~\ref{sec:last} we shall estimate the sum of the terms with $2^j<\sqrt n$ by its rank and the sum with $2^j>n^4$ by its Hilbert--Schmidt norm. Here we consider the intervening blocks. We use $n,H=H_k$ and $h=h_{d,k}$ from \eqref{eq:filter-scales}, and define
\begin{equation}\label{eq:window-def}
 \begin{split}
 \mathcal I_k:=&\left\{j\in\mathbb N:\frac{k}{2}\le j\le4k\right\},\\
 \mathcal H_k:=&\bigoplus_{j\in\mathcal I_k}\C^{N_j},\\
 U:=&\bigoplus_{j\in\mathcal I_k}U_j,\\
 q_k:=&2\sum_{j\in\mathcal I_k} K_j.
 \end{split}
\end{equation}
Here $\dim\mathcal H_k\le\sum_{j\le4k}2^j\le2n^4$ and $N_{\min}\ge\sqrt n$. By \eqref{eq:cutoffs},
\[
 q_k\le 8k\,2^{(4k)^{\frac{99}{100}}},\quad
 \frac{\log q_k}{\log n}\to0.
\]
The coordinates must work for every nuclear representation chosen after the unitaries have been fixed. For each fixed $d$, the support bound $q_k=n^{o(1)}$ will allow us to use a net whose logarithmic cardinality is at most $n^{1+o(1)}$. The exponent in the concentration bound for each point of the net is of order $n^{3/2-o(1)}$. Thus the sum of the exceptional probabilities over the net and over $k$ is finite. We use this comparison to prove the following uniform estimate.

\begin{lemma}\label{lem:random}
With probability one, simultaneously for all integers $d\ge1$,
\begin{equation}\label{eq:uniform}
 \sup_{S,F}\big|\tr h_{d,k}(F^*US)\big|\ \to\ 0,
\end{equation}
where the supremum is over all $S,F:\ell_2\to\mathcal H_k$ such that
\[
 Z:=\begin{pmatrix}S\\ F\end{pmatrix},\quad
 \|Z\|_2^2\le k^3,\quad |\supp(Ze_i)|\le q_k\quad(i\ge1).
\]
\end{lemma}

\subsection{Reduction to a set of positive matrices}

Fix an arbitrary positive integer $d$. The matrices $S,F$ may depend on the unitaries. We first reduce the assertion to a supremum over a deterministic set of positive matrices. We truncate their eigenvalues to obtain a Lipschitz estimate, apply \eqref{eq:concentration} on a finite net and then estimate the error uniformly.

On $\mathcal H_k\oplus\mathcal H_k$ let
\[
 J:=\begin{pmatrix}0&0\\ U&0\end{pmatrix},\quad V:=ZZ^*,
 \quad B_V:=V^{\frac{1}{2}}JV^{\frac{1}{2}}.
\]
Consider the polar decomposition $Z=V^{1/2}Q$. Then $Q$ maps $(\ker Z)^\perp$ isometrically onto the range of $V$, and
\[
                F^*US=Z^*JZ=Q^*B_VQ.
\]
Both $B_V$ and $B_V^*$ vanish on $\ker V$. Thus the restrictions of $F^*US$ to $(\ker Z)^\perp$ and of $B_V$ to $\operatorname{ran}V$ are unitarily equivalent. For any unitary $D$, it follows from the definition of $h$ that
\[
 h(D^*BD)=D^*h(B)D,\quad h(B\oplus0)=h(B)\oplus0.
\]
It follows that $\tr h(F^*US)=\tr h(B_V)$.

The possible values of $V$ form the set
\begin{equation}\label{eq:convex}
 \mathcal V_k:=k^3\conv
 \big(\{0\}\cup\{vv^*:\|v\|_2=1,\ |\supp v|\le q_k\}\big).
\end{equation}
Indeed, for $z_i:=Ze_i$ we have
\[
 \frac{V}{k^3}=\sum_{i:z_i\ne0}
 \frac{\|z_i\|_2^2}{k^3}\frac{z_i z_i^*}{\|z_i\|_2^2},
 \quad \sum_i\frac{\|z_i\|_2^2}{k^3}\le1.
\]
In each finite partial sum we assign the remaining mass to zero. The set in the convex hull is compact, as it is the union of finitely many continuous images of spheres and the origin. Its convex hull is compact in finite dimension, so it contains the limit of the partial sums. Conversely, given
\[
 V=k^3\sum_{i=1}^a\alpha_i v_iv_i^*,\quad
 \alpha_i\ge0,\quad \sum_{i=1}^a\alpha_i\le1
\]
with the $v_i$ as in \eqref{eq:convex}, take $Ze_i:=k^{3/2}\sqrt{\alpha_i}\,v_i$ for $i\le a$ and zero otherwise. Hence
\begin{equation}\label{eq:positive-reduction}
 \sup_{S,F}|\tr h(F^*US)|
     =\sup_{V\in\mathcal V_k}|\tr h(B_V)|.
\end{equation}
For each $k$, the trace $\tr h(B_V)$ depends continuously on $V$ and the unitaries, so the supremum of its modulus on the deterministic compact set $\mathcal V_k$ equals the supremum on a fixed countable dense subset and is measurable.

For the ordinary trace there is a simple uniform estimate. Since $\|v\|_1^2\le q_k$ for each unit vector in \eqref{eq:convex}, $|v^*Jv|\le q_k\max_{r,s}|J_{rs}|$. Consequently
\begin{equation}\label{eq:linear}
 \epsilon_k:=\sup_{V\in\mathcal V_k}|\tr JV|
 \le k^3 q_k\max_{j\in\mathcal I_k,r,s}|(U_j)_{rs}|
 \to0
 \quad\text{almost surely}.
\end{equation}
Indeed, \eqref{eq:q7flat} holds eventually, and $k/2\le j\le4k$ implies
\[
 \sqrt{\frac{j}{2^j}}\le 2\sqrt k\,n^{-\frac{1}{4}},\quad
 k^{\frac{7}{2}}q_k n^{-\frac{1}{4}}=n^{-\frac{1}{4}+o(1)}.
\]
\subsection{Truncation and concentration for a fixed matrix}

Let $l:=k^{10}/n$. We truncate the eigenvalues of $V$ at this level, so that
\[
 V=\sum_i \nu_i b_ib_i^*,\quad V':=\sum_i\min\{\nu_i,l\} b_ib_i^*,
\]
where $(b_i)$ is an orthonormal eigenbasis. We define
\begin{equation}\label{eq:clipped-parameter}
 C_V:=(V')^{\frac{1}{2}}J(V')^{\frac{1}{2}},\quad
 \Phi_V:=\tr h(C_V)-\tr JV'.
\end{equation}
Truncation controls the Lipschitz constant of $\Phi_V$, but $V'$ need not belong to $\mathcal V_k$. We can apply \eqref{eq:linear} to $V$. Subtracting $\tr JV'$ in the definition of $\Phi_V$ allows us to retain $\tr JV$ and apply the rank estimate to $g(C_V)-g(B_V)$.

Since $\sum_i \nu_i\le k^3$, we have
\[
 \rank(V-V')=\rank\big(V^{\frac{1}{2}}-(V')^{\frac{1}{2}}\big)
 =\#\{i:\nu_i>l\}\le \frac{k^3}{l}=\frac{n}{k^7}.
\]
With $D:=V^{1/2}-(V')^{1/2}$, we obtain
\[
 B_V-C_V=DJV^{\frac{1}{2}}+(V')^{\frac{1}{2}}JD,\quad
 \rank(B_V-C_V)\le\frac{2n}{k^7}.
\]
By cyclicity, $\tr B_V=\tr JV$ and $\tr C_V=\tr JV'$. Thus
\[
 \tr h(B_V)-\tr JV-\Phi_V=\tr\big(g(C_V)-g(B_V)\big),
\]
so by \eqref{eq:filter-rank}
\begin{equation}\label{eq:clipped}
 |\tr h(B_V)-\tr JV-\Phi_V|\lesssim_d \frac{H}{k^7}=o(1).
\end{equation}
In view of \eqref{eq:positive-reduction}, \eqref{eq:linear} and \eqref{eq:clipped}, it suffices to show that
\[
 \sup_{V\in\mathcal V_k}|\Phi_V|\to0
 \quad\text{almost surely}.
\]

For the moment, fix an arbitrary \emph{deterministic} $V\in\mathcal V_k$. Since $P_{-B}=P_B$ in Lemma~\ref{lem:filter}, $h$ is odd. Changing the signs of all $U_j$ in the sum changes the sign of $\Phi_V$. Hence $\E\Phi_V=0$. We have
\[
 \|V'\|_2\le(lk^3)^{\frac{1}{2}},\quad
 \|C_V\|\le l,\quad \|C_V\|_2\le(lk^3)^{\frac{1}{2}}.
\]
For instance, the last assertion follows from $\|(V')^{1/2}\|\le\sqrt l$ and $\|(V')^{1/2}\|_2^2=\tr V'\le k^3$. For a change $\Delta J$ of $J$ we have
\[
 \|\Delta C_V\|_2\le l\|\Delta J\|_2,\quad
 |\tr((\Delta J)V')|\le (lk^3)^{\frac{1}{2}}\|\Delta J\|_2.
\]
The values $C_V,\widehat C_V$ at the two choices of unitaries satisfy $n\max\{\|C_V\|,\|\widehat C_V\|\}\le nl=k^{10}$. We can therefore apply \eqref{eq:filter-local} to obtain
\begin{align*}
 |\Delta\Phi_V|
 \le&\frac{nL_d(k^{10})}{H^2}
     (\|C_V\|_2+\|\widehat C_V\|_2)\|\Delta C_V\|_2
     +|\tr((\Delta J)V')|\\
 \le&(lk^3)^{\frac{1}{2}}\big(1+2nl L_d(k^{10})\big)\|\Delta J\|_2.
\end{align*}
Since $\|\Delta J\|_2\le2\dist(W,\widehat W)$ and $L_d(k^{10})\lesssim_d k^{20d-10}$, a Lipschitz constant is
\[
 2(lk^3)^{\frac{1}{2}}\big(1+2nl L_d(k^{10})\big)
 \lesssim_d \frac{k^{20d+\frac{13}{2}}}{\sqrt n}.
\]
Since $N_{\min}\ge\sqrt n$, we take $t=1/k$ in \eqref{eq:concentration} and obtain, for some $c_d>0$,
\begin{equation}\label{eq:dev}
 \prob\left\{|\Phi_V|>\frac{1}{k}\right\}\le 4\exp\!\left(-\frac{c_d n^{\frac{3}{2}}}{k^{40d+15}}\right).
\end{equation}
\subsection{A deterministic net}

To apply \eqref{eq:dev} simultaneously to many matrices, we shall approximate $\mathcal V_k$ by a finite set chosen independently of the unitaries $W_j$. We need the logarithm of its cardinality to be small compared with $n^{3/2}/k^{40d+15}$.

\begin{lemma}\label{lem:net}
Fix an integer $d\ge1$. For $k\ge1$ let
\begin{equation}\label{eq:net-radius}
 n:=2^k,\quad D:=40d+4,\quad \delta:=n^{-\frac{1}{2}}k^{-D}.
\end{equation}
The set $\mathcal V_k$ in \eqref{eq:convex} has a deterministic $\delta$-net $\mathcal A_k\subset\mathcal V_k$ in Hilbert--Schmidt norm with
\begin{equation}\label{eq:net}
                  \log|\mathcal A_k|\le n^{1+o(1)}.
\end{equation}
\end{lemma}

\begin{proof}
In the Hilbert space of self-adjoint matrices we use Maurey's empirical method as in the proof of \cite[Proposition~9.15]{Tropp}. For an arbitrary $V\in\mathcal V_k$, let $\xi$ take values in the set inside the convex hull in \eqref{eq:convex}, with $\E\xi=V/k^3$. For independent copies $\xi_1,\ldots,\xi_a$ we have
\[
 \E\left\|\frac{k^3}{a}\sum_{i=1}^a\xi_i-V\right\|_2^2
    =\frac{k^6}{a}\E\|\xi-\E\xi\|_2^2\le\frac{k^6}{a}.
\]
Here the mixed terms have expectation zero by independence. Take $a:=\lceil16nk^{2D+8}\rceil$. At least one such average lies within $k^3/\sqrt a\le\delta/(4k)$ of $V$.

For each nonempty support of cardinality $r\le q_k$, choose a maximal $\eta$-separated subset of its unit sphere, where $\eta:=\delta/(4k^3)$. By maximality the subset is an $\eta$-net. The open balls of radius $\eta/2$ about its points are disjoint and contained in the ball of radius $1+\eta/2$ in $\mathbb R^{2r}$. Comparing volumes, we get at most
\[
 \left(1+\frac{2}{\eta}\right)^{2r}\le\left(1+\frac{8k^3}{\delta}\right)^{2q_k}
\]
points. There are at most $(1+4n^4)^{q_k}$ supports, by listing their indices in increasing order and padding with zeros. For unit vectors $v,w$,
\[
 \|vv^*-ww^*\|_2
 \le\|(v-w)v^*\|_2+\|w(v-w)^*\|_2=2\|v-w\|_2.
\]
We replace each nonzero $\xi_i$ by the corresponding matrix from these nets and keep zero as a separate choice. The total error, including the sampling step, is at most
\[
 \frac{k^3}{\sqrt a}+2k^3\eta\le\frac{\delta}{4k}+\frac{\delta}{2}
 \le\delta.
\]
By \eqref{eq:convex}, all the rescaled averages so obtained lie in $\mathcal V_k$. They form a deterministic net with
\[
 \log|\mathcal A_k|\lesssim a q_k\log\left(\frac{Cn^4k^3}{\delta}\right)=n^{1+o(1)}.
\]
Here $d$ and $D$ are fixed, $a=n^{1+o(1)}$, $q_k=n^{o(1)}$, and $\log(Cn^4k^3/\delta)=O_d(k)$.
\end{proof}

We now use the net to pass from concentration for a fixed matrix to the uniform estimate.
\begin{proof}[Proof of Lemma~\ref{lem:random}]
Fix $d\ge1$, take the net in Lemma~\ref{lem:net}, and let $D,\delta$ be as in \eqref{eq:net-radius}. For each $V$ in this net we have \eqref{eq:dev} for the variable $\Phi_V$ defined in \eqref{eq:clipped-parameter}. Since $c_d n^{3/2}/k^{40d+15}=n^{3/2-o(1)}$, we obtain from the union bound and \eqref{eq:net}, for large $k$,
\begin{align*}
 \prob\left\{\max_{V\in\mathcal A_k}|\Phi_V|>\frac{1}{k}\right\}
 \le&4\exp\left(\log|\mathcal A_k|-\frac{c_d n^{\frac{3}{2}}}{k^{40d+15}}\right)\\
 \le&4\exp(-n^{\frac{5}{4}}).
\end{align*}
The last bound is summable. By the first Borel--Cantelli lemma, almost surely,
\[
 \max_{V\in\mathcal A_k}|\Phi_V|\le\frac{1}{k}
 \quad\text{for all sufficiently large }k.
\]
No independence between the events for different values of $k$ is needed.

It remains to estimate the error in passing from the net to the whole of $\mathcal V_k$. Fix a realization for which the last assertion and \eqref{eq:linear} hold. Given $V\in\mathcal V_k$, take $V_0\in\mathcal A_k$ such that $\|V-V_0\|_2\le\delta$. For positive inputs the map $V\mapsto V'$ agrees with the metric projection in the real Hilbert space of self-adjoint matrices onto the closed convex set $\{P:0\le P\le lI\}$. Indeed, in an eigenbasis of $V$ one can drop the off-diagonal entries of a competitor, after which the minimization is scalar. With the real inner product $\langle P,Q\rangle:=\tr(PQ)$, we use minimality along the segments from $V'$ to $V_0'$ and from $V_0'$ to $V'$ to obtain
\[
 \langle V-V',V_0'-V'\rangle\le0,\quad
 \langle V_0-V_0',V'-V_0'\rangle\le0.
\]
Adding and applying Cauchy--Schwarz yields
\[
 \|V'-V_0'\|_2^2\le\langle V-V_0,V'-V_0'\rangle
 \le\delta\|V'-V_0'\|_2.
\]
For positive matrices $P,Q$ one has
\[
                 \|P^{\frac{1}{2}}-Q^{\frac{1}{2}}\|_4^2\le\|P-Q\|_2.
\]
To see this, diagonalize $D_0:=P^{1/2}-Q^{1/2}$, say with diagonal entries $d_i$. In this basis
\[
 |(P-Q)_{ii}|=|(P^{\frac{1}{2}}D_0+D_0Q^{\frac{1}{2}})_{ii}|
 =|d_i|\big((P^{\frac{1}{2}})_{ii}+(Q^{\frac{1}{2}})_{ii}\big)\ge |d_i|^2.
\]
Squaring and summing over the diagonal, we obtain $\|D_0\|_4^4=\sum_i|d_i|^4\le\|P-Q\|_2^2$. For $R:=(V')^{1/2}$, $T:=(V_0')^{1/2}$ we obtain
\[
 \|R-T\|_4\le\delta^{\frac{1}{2}},\quad
 \max\{\|R\|_4^4,\|T\|_4^4\}\le lk^3.
\]
For any two compatible matrices, we have by Cauchy--Schwarz
\[
 \|AB\|_2^2=\tr(A^*ABB^*)\le\|A^*A\|_2\|BB^*\|_2
 =\|A\|_4^2\|B\|_4^2.
\]
Applying this inequality to $(R-T)JR+TJ(R-T)$ and using $\|J\|\le1$, we get
\[
 \|C_V-C_{V_0}\|_2\le(\|R\|_4+\|T\|_4)\|R-T\|_4
              \le 2(lk^3)^{\frac{1}{4}}\delta^{\frac{1}{2}}.
\]
Another application of \eqref{eq:filter-local} yields
\begin{align*}
 |\tr h(C_V)-\tr h(C_{V_0})|
 \lesssim_d& n k^{20d-10}(lk^3)^{\frac{3}{4}}\delta^{\frac{1}{2}}\\
 =&k^{20d-\frac{1}{4}}n^{\frac{1}{4}}\delta^{\frac{1}{2}}=k^{-\frac{9}{4}}.
\end{align*}
For the linear term, an estimate in terms of the dimension of $\mathcal H_k$ would be too large. We therefore apply \eqref{eq:linear} to the original matrices and estimate the difference of the discarded parts separately. We have
\begin{align*}
 \rank((V-V')-(V_0-V_0'))\le&\frac{2n}{k^7},\\
 \|(V-V')-(V_0-V_0')\|_2\le&\|V-V_0\|_2+\|V'-V_0'\|_2\le2\delta.
\end{align*}
By $\|J\|\le1$ and Cauchy--Schwarz on the singular values,
\begin{align*}
 |\tr J(V'-V_0')|
 \le& 2\epsilon_k+\|(V-V')-(V_0-V_0')\|_1\\
 \le& 2\epsilon_k+2\delta\left(\frac{2n}{k^7}\right)^{\frac{1}{2}}.
\end{align*}
Both estimates are uniform in $V$. We have proved
\[
 \sup_{V\in\mathcal V_k}|\Phi_V|
 \le k^{-1}+O_d(k^{-\frac{9}{4}})+2\epsilon_k+2\sqrt2\,k^{-D-\frac{7}{2}}=o(1).
\]
Combining \eqref{eq:linear} and \eqref{eq:clipped}, we obtain
\[
 \sup_{V\in\mathcal V_k}|\tr h(B_V)|
 \le\epsilon_k+\sup_{V\in\mathcal V_k}|\Phi_V|+O_d\left(\frac{H}{k^7}\right)=o(1).
\]
By \eqref{eq:positive-reduction}, this proves \eqref{eq:uniform} for each fixed $d$. The countable intersection of these events still has probability one, as required.
\end{proof}

\section{Proof of \texorpdfstring{Theorem~\ref{thm:main}}{the main theorem}}\label{sec:last}

We choose once and for all a sequence of unitaries in the intersection of the events of probability one in Section~\ref{sec:random}. For the assertion about finite powers we impose the additional countable family of conditions of probability one verified in Proposition~\ref{prop:q7-finite-powers}. Thus \eqref{eq:q7flat} and \eqref{eq:uniform} hold, the latter for every $d$. We define $X$ by \eqref{eq:q7space} with the initial segment chosen in Section~\ref{sec:q7body}. We proved Theorem~\ref{thm:main}(i) there. We now turn to (ii).

\subsection{The sum over the intervening blocks}

Take an arbitrary $T_0\in\N(X)$. As in Section~\ref{sec:trace}, choose $a\ge1$ so that $T:=T_0/a$ has a representation of the form \eqref{eq:normalization}. For the matrix $A$ in \eqref{eq:matrix} fix the decomposition $A=R+\sum_j B_j$ in Lemma~\ref{lem:split}. We shall prove the first limit in \eqref{eq:two-limits} without any assumption on the powers of $T$.

Fix an arbitrary integer $d\ge1$. Use $n,H_k,h_{d,k}$ as in \eqref{eq:filter-scales} and $\mathcal I_k$ as in \eqref{eq:window-def}. Let
\begin{equation}\label{eq:sum-window}
 B(k):=\sum_{j\in\mathcal I_k}B_j.
\end{equation}
For a Hilbert--Schmidt operator $B$ and $t>0$, define
\begin{equation}\label{eq:lambda}
 \Lambda_k(B,t):=\frac{1}{n}\sum_i\min\left\{1,\frac{n^2s_i(B)^2}{t^2}\right\}.
\end{equation}
This expression measures both the rank of the part of $B$ above the threshold $t/n$ and the Hilbert--Schmidt norm of what is left. More precisely, if $B_>$ is the sum of the singular terms of $B$ with $s_i(B)>t/n$, then
\begin{equation}\label{eq:threshold}
       \Lambda_k(B,t)=\frac{\rank B_>}{n}
                        +\frac{n}{t^2}\|B-B_>\|_2^2.
\end{equation}
The threshold has the variational description
\begin{equation}\label{eq:variation}
 \Lambda_k(B,t)=
 \min_{\rank D<\infty}
 \left(\frac{\rank D}{n}+\frac{n}{t^2}\|B-D\|_2^2\right).
\end{equation}
Indeed, if $\rank D=r$, then \eqref{eq:approximation} implies $s_{i+r}(B)\le s_i(B-D)$ for every $i\ge1$. Estimating each of the first $r$ summands by $1/n$, we obtain
\[
 \Lambda_k(B,t)\le\frac{r}{n}+\frac{n}{t^2}\sum_{i\ge1}s_{i+r}(B)^2
 \le\frac{r}{n}+\frac{n}{t^2}\|B-D\|_2^2.
\]
Equality holds for $D=B_>$ by \eqref{eq:threshold}.

We extend \eqref{eq:lambda} to $k\in\mathbb Z$ by the same formula with $n=2^k$. For each $k$ this quantity is nonincreasing in $t$.

We first show that the intervening blocks satisfy
\begin{equation}\label{eq:window}
                         \tr h_{d,k}(B(k))\to0.
\end{equation}
For the factors in \eqref{eq:AB}, let
\[
 Sx:=(S_jx)_{j\in\mathcal I_k},\quad
 Fx:=(F_jx)_{j\in\mathcal I_k},\quad
 Z:=\begin{pmatrix}S\\ F\end{pmatrix}.
\]
By \eqref{eq:window-def}, \eqref{eq:sum-window} and Lemma~\ref{lem:split},
\[
 B(k)=F^*US,\quad
 |\supp(Ze_i)|\le 2\sum_{j\in\mathcal I_k}K_j=q_k.
\]
Moreover, by \eqref{eq:cost},
\[
 \|S\|_2^2+\|F\|_2^2\le\sum_{j\in\mathcal I_k}a_j^2\mu_j
            \le 2\max_{j\in\mathcal I_k}a_j^2=O(k\log^2(k+2)).
\]
This is at most $k^3$ for large $k$. Thus Lemma~\ref{lem:random} applies even though we chose $T$ and its representation after fixing the unitaries. We apply the lemma before taking any singular value truncations of $B(k)$.

\subsection{A common choice of scale}

For the first limit in \eqref{eq:two-limits} we need an estimate for the truncation of $R$ and a way to separate singular terms of $R$ and $B(k)$ above two different thresholds. For the second limit we need an estimate for $\Lambda_k(A,H_k^{1/d})$. The choice of $k$ may depend on $d$ and on the representation.

\begin{lemma}\label{lem:scale}
With $A,R,B(k)$ and $d$ as above, let
\begin{equation}\label{eq:scale-parameters}
 u_m:=1+\log(m+2),\quad M:=u_m^{30d+20}.
\end{equation}
For every sufficiently large integer $m$ we can choose $k=k(m)$ with $m\le k<2m$ so that, as $m\to\infty$,
\begin{equation}\label{eq:sel1}
 \Lambda_k(A,H_k^{\frac{1}{d}})=o(1),\quad
 |\tr R_{[2^k]}-\tau(R)|=o(1),
\end{equation}
\begin{equation}\label{eq:sel2}
 \Lambda_k(R,1)\le m^{-\frac{1}{8}},\quad
 \Lambda_k(B(k),M)\le \frac{u_m^4}{M}.
\end{equation}
\end{lemma}

\begin{proof}
We estimate the four quantities on average, using truncations that depend only on $m$. The last two estimates will then hold for all but $o(m)$ choices of $k$.

For Hilbert--Schmidt operators $B,D$ we have
\begin{equation}\label{eq:lambda-sum}
 \Lambda_k(B+D,t)\le 2\Lambda_k(B,t)+2\Lambda_k(D,t),
\end{equation}
\begin{equation}\label{eq:lambda-size}
 \Lambda_k(D,t)\le \min\left\{\frac{n\|D\|_2^2}{t^2},\frac{\rank D}{n}\right\}.
\end{equation}
For \eqref{eq:lambda-sum} add the minimizers for $B$ and $D$ in \eqref{eq:variation} and use subadditivity of rank together with $\|E+F\|_2^2\le2\|E\|_2^2+2\|F\|_2^2$ for the remainders. For \eqref{eq:lambda-size} take the zero approximant and, when $D$ has finite rank, $D$ itself.

If $B$ is trace class, then
\begin{equation}\label{eq:lambda-trace}
            \sum_{k\in\mathbb Z}\Lambda_k(B,t)\le\frac{4\|B\|_1}{t}.
\end{equation}
Indeed, for $x>0$ choose $r$ so that $2^rx\le1<2^{r+1}x$. Then
\[
 \sum_{k\in\mathbb Z}\min\{2^{-k},2^kx^2\}
   =2^{r+1}x^2+2^{-r}\le4x.
\]
Taking $x=s_i(B)/t$ for each positive singular value and interchanging the sums of nonnegative terms, we obtain
\[
 \sum_{k\in\mathbb Z}\Lambda_k(B,t)
 =\sum_i\sum_{k\in\mathbb Z}
     \min\left\{2^{-k},2^k \frac{s_i(B)^2}{t^2}\right\}\le\frac{4}{t}\sum_i s_i(B).
\]
We use the average $\av_k$ in \eqref{eq:average}. To apply \eqref{eq:lambda-trace}, let
\[
 R^{(m)}:=R_{[2^{4m}]},\quad B^{(m)}:=\sum_{j\le8m}B_j.
\]
By \eqref{eq:kyfan} in Lemma~\ref{lem:one}, $s_i(R)\le i^{-1}\mathcal K_i(R) \lesssim i^{-1}(1+\log i)^b$. In particular,
\[
 \sum_{2^r<i\le2^{r+1}}s_i(R)^2\lesssim
  2^r\big(2^{-r}(1+r)^b\big)^2.
\]
Consequently
\[
 \|R^{(m)}\|_1\lesssim m^b,\quad
 \|R-R^{(m)}\|_2^2\lesssim\sum_{r\ge4m}(1+r)^{2b}2^{-r}
                         \lesssim m^{2b}2^{-4m}.
\]
On the other hand, by \eqref{eq:cost}, \eqref{eq:smallB} and $\sum_j\mu_j\le2$,
\[
 \|B^{(m)}\|_1\lesssim m u_m^2,\quad
                \sum_{j>r}\|B_j\|_2\lesssim 2^{-\frac{r}{3}}.
\]
The first estimate uses $\max_{j\le8m} a_j^2\lesssim m u_m^2$. The second holds for every $r\ge0$, since $\sum_{j>r}\mu_j2^{-j/3}\le2\cdot 2^{-r/3}$.

We apply \eqref{eq:lambda-sum} to $R^{(m)}+(R-R^{(m)})$. Using \eqref{eq:lambda-trace} for the first term and \eqref{eq:lambda-size} for the second, with $n\le2^{2m}$, we obtain
\begin{align*}
 \av_k\Lambda_k(R,1)
 \lesssim& m^{-1}\|R^{(m)}\|_1+2^{2m}\|R-R^{(m)}\|_2^2\\
 \lesssim& m^{b-1}+m^{2b}2^{-2m}\lesssim m^{-\frac{1}{4}}.
\end{align*}
For $A$ let $A^{(m)}:=R^{(m)}+B^{(m)}$. To apply \eqref{eq:lambda-trace} with a fixed threshold, first use $H_k^{1/d}\ge u_m^{10}$. Then
\begin{align*}
 \av_k\Lambda_k(A,H_k^{\frac{1}{d}})
 \le& \av_k\Lambda_k(A,u_m^{10})\\
 \lesssim&\frac{\|A^{(m)}\|_1}{m u_m^{10}}
          +\frac{2^{2m}}{u_m^{20}}\|A-A^{(m)}\|_2^2\\
 \lesssim&\frac{m^{b-1}+u_m^2}{u_m^{10}}
    +\frac{2^{2m}}{u_m^{20}}
       \big(m^{2b}2^{-4m}+2^{-\frac{16m}{3}}\big)=o(1).
\end{align*}
For $B(k)$ we use
\[
 B(k)=B^{(m)}-\sum_{j<\frac{k}{2}}B_j-\sum_{4k<j\le8m}B_j.
\]
By \eqref{eq:cost} and \eqref{eq:smallB},
\[
 \rank\Big(\sum_{j<\frac{k}{2}}B_j\Big)
 \le\sum_{j<\frac{k}{2}}2^j\le2\sqrt n,\quad
 \Big\|\sum_{4k<j\le8m}B_j\Big\|_2\lesssim 2^{-\frac{4k}{3}}.
\]
We apply \eqref{eq:lambda-sum} twice, first separating $B^{(m)}$ from the two subtracted sums and then separating those sums from each other. By \eqref{eq:lambda-size} and \eqref{eq:lambda-trace},
\begin{align*}
 \av_k\Lambda_k(B(k),M)
 \lesssim& \frac{\|B^{(m)}\|_1}{mM}
           +\av_k\big(n^{-\frac{1}{2}}+n\,\frac{2^{-\frac{8k}{3}}}{M^2}\big)\\
 \lesssim& \frac{u_m^2}{M}+2^{-\frac{m}{2}}+\frac{2^{-\frac{5m}{3}}}{M^2}.
\end{align*}
We now select the scales satisfying the last two estimates in the lemma. Let
\[
 G_m:=\{m\le k<2m:\Lambda_k(R,1)\le m^{-\frac{1}{8}},\ \Lambda_k(B(k),M)\le \frac{u_m^4}{M}\}.
\]
By Markov's inequality for the uniform measure on these $m$ integers,
\[
 1-\frac{|G_m|}{m}
 \le m^{\frac{1}{8}}\av_k\Lambda_k(R,1)
     +\frac{M}{u_m^4}\av_k\Lambda_k(B(k),M).
\]
Combining the preceding estimates, we obtain
\[
 1-\frac{|G_m|}{m}
 \lesssim m^{-\frac{1}{8}}+u_m^{-2}
      +\frac{M2^{-\frac{m}{2}}}{u_m^4}+\frac{2^{-\frac{5m}{3}}}{Mu_m^4}=o(1).
\]
In particular, $G_m\ne\varnothing$ for all large $m$. It follows from \eqref{eq:oneavg} and the estimate for $A$ that
\[
 a_{m,k}:=\Lambda_k(A,H_k^{\frac{1}{d}})+|\tr R_{[2^k]}-\tau(R)|
 \quad\text{satisfies}\quad \av_k a_{m,k}=o(1).
\]
We choose $k=k(m)\in G_m$ minimizing $a_{m,k}$ there. All the summands are nonnegative, so
\[
 a_{m,k}\le |G_m|^{-1}\sum_{r\in G_m}a_{m,r}
       \le\frac{m}{|G_m|}\av_r a_{m,r}=o(1),
\]
where the last average is over the whole interval. The same $k$ therefore satisfies \eqref{eq:sel1} and \eqref{eq:sel2}.
\end{proof}

\subsection{Recovery of the diagonal sum}

We now use the scale chosen in Lemma~\ref{lem:scale} to recover $\tau(A)$ from the trace of an operator of small rank. For the intervening blocks we already have \eqref{eq:window}. We use the local estimate in Lemma~\ref{lem:filter} for the remaining terms.

\begin{lemma}\label{lem:recover}
Fix the unitaries and the representation \eqref{eq:normalization} as above. For every fixed integer $d\ge1$, take a sequence $k=k(m)$ as in Lemma~\ref{lem:scale}. Then
\begin{equation}\label{eq:recover-A}
 \tr h_{d,k}(A)=\tau(A)+o(1)\quad(m\to\infty).
\end{equation}
\end{lemma}

\begin{proof}
With $u_m,M$ as in \eqref{eq:scale-parameters}, let
\[
 n=2^k,\quad H=H_k,\quad h:=h_{d,k},\quad C:=B(k).
\]
All limits below are taken as $m\to\infty$ with $d$ fixed. Since $k(m)\ge m$, the limit in \eqref{eq:window} holds along this choice of $k$.

Let $R_>$ be the sum of the singular terms of $R$ with $s_i(R)>1/n$. We use the decomposition $A=L+C+E$, where
\[
 L:=R_>+\sum_{j<\frac{k}{2}}B_j,\quad
 E:=R-R_>+\sum_{j>4k}B_j.
\]
By \eqref{eq:threshold} and \eqref{eq:sel2},
\[
          \frac{\rank R_>}{n}+n\|R-R_>\|_2^2\le m^{-\frac{1}{8}}.
\]
In particular, $\rank(R_>)<n$ for large $m$, so the fixed truncation $R_{[n]}$ contains every term of $R_>$. Hence
\[
 \|R_{[n]}-R_>\|_1\le\sqrt n\,\|R_{[n]}-R_>\|_2
               \le\sqrt n\,\|R-R_>\|_2\le m^{-\frac{1}{16}}.
\]
By \eqref{eq:diagonal-split} and \eqref{eq:smallB} in Lemma~\ref{lem:split},
\[
 \tau(A)=\tau(R)+\sum_j\tr B_j,\quad
 \sum_{j\ge \frac{k}{2}}|\tr B_j|
 \lesssim 2^{-\frac{k}{6}}\sum_j\mu_j=O(2^{-\frac{k}{6}}).
\]
Combining these estimates with \eqref{eq:sel1}, we obtain
\begin{equation}\label{eq:Ltrace}
 |\tr L-\tau(A)|
 \le m^{-\frac{1}{16}}+|\tr R_{[n]}-\tau(R)|
                         +\sum_{j\ge \frac{k}{2}}|\tr B_j|=o(1).
\end{equation}
We also have
\begin{equation}\label{eq:LE}
 \frac{\rank L}{n}\le m^{-\frac{1}{8}}+2n^{-\frac{1}{2}},\quad
 \sqrt n\,\|E\|_2\lesssim m^{-\frac{1}{16}},\quad n\|E\|\le2
\end{equation}
for large $m$. Indeed, the rank estimate follows by adding $\sum_{j<k/2}2^j\le2\sqrt n$ to the estimate for $\rank R_>$. Since $\|R-R_>\|\le1/n$ and $\sum_{j>4k}\|B_j\|_2\lesssim n^{-4/3}$, we get
\[
 \sqrt n\,\|E\|_2\le m^{-\frac{1}{16}}+O(n^{-\frac{5}{6}}),\quad
 n\|E\|\le 1+O(n^{-\frac{1}{3}}).
\]
We explain how to remove $L$ and $E$ from the argument of $h$. For a Hilbert--Schmidt operator $B$ and a finite-rank operator $D$, let
\[
 \Delta(B,D):=\tr h(B+D)-\tr h(B)-\tr D.
\]
Since $h(B+D)-h(B)-D=g(B)-g(B+D)$, it follows from \eqref{eq:filter-rank} that
\begin{equation}\label{eq:remove}
                |\Delta(B,D)|\lesssim_d \frac{H\rank(D)}{n}.
\end{equation}
Here we take the trace only of the difference of the two values of $g$. Since $k<2m$, we have $H\lesssim_d u_m^{10d}$. By \eqref{eq:LE},
\[
 |\Delta(C+E,L)|\lesssim_d u_m^{10d}(m^{-\frac{1}{8}}+2n^{-\frac{1}{2}})=o(1).
\]
To remove $E$ using \eqref{eq:filter-local}, we first truncate $C$ to control both the operator norm and the Hilbert--Schmidt norm. Let $D$ be the sum of the singular terms of $C$ with $s_i(C)>M/n$ and let $C_0:=C-D$. By \eqref{eq:threshold} and \eqref{eq:sel2},
\[
 \frac{\rank D}{n}+\frac{n}{M^2}\|C_0\|_2^2\le\frac{u_m^4}{M},
 \quad n\|C_0\|\le M.
\]
Since $M=u_m^{30d+20}\ge u_m^4$, we obtain
\[
 \sqrt n\,\|C_0\|_2\le M^{\frac{1}{2}}u_m^2\le M.
\]
We subtract the \emph{same} $D$ from $C+E$ and $C$. More precisely,
\begin{align*}
 \tr h(C+E)=&\tr h(C_0+E)+\tr D+\Delta(C_0+E,D),\\
 \tr h(C)=&\tr h(C_0)+\tr D+\Delta(C_0,D).
\end{align*}
Subtracting the second identity from the first cancels $\tr D$. Using $\tr h(A)=\tr h(C+E)+\tr L+\Delta(C+E,L)$, we get
\begin{equation}\label{eq:account}
 \begin{split}
 \tr h(A)-\tau(A)
  =&\tr L-\tau(A)+\tr h(C)+\Delta(C+E,L)\\
     &{}+\Delta(C_0+E,D)-\Delta(C_0,D)\\
     &{}+\tr h(C_0+E)-\tr h(C_0).
 \end{split}
\end{equation}
We do not need to estimate $\tr D$.

By \eqref{eq:remove} the absolute value of the second line in \eqref{eq:account} is at most
\[
 C_d H\frac{\rank D}{n}
 \lesssim_d \frac{u_m^{10d+4}}{M}=u_m^{-20d-16}=o(1).
\]
For the last line we apply \eqref{eq:filter-local} with the parameter $M+2$, since $n\max\{\|C_0\|,\|C_0+E\|\}\le M+2$ by \eqref{eq:LE}. Thus
\begin{align*}
 |\tr h(C_0+E)-\tr h(C_0)|
 \le& n L_d(M+2)(2\|C_0\|_2+\|E\|_2)\|E\|_2\\
 \lesssim_d& (M+2)^{2d}m^{-\frac{1}{16}}=o(1).
\end{align*}
Indeed, $L_d(M+2)\lesssim_d(M+2)^{2d-1}$, and for fixed $d$,
\[
 (M+2)^{2d}m^{-\frac{1}{16}}
 \lesssim_d (1+\log(m+2))^{2d(30d+20)}m^{-\frac{1}{16}}\to0.
\]
The first line in \eqref{eq:account} tends to zero by \eqref{eq:Ltrace}, \eqref{eq:window} and the estimate for $\Delta(C+E,L)$. This proves \eqref{eq:recover-A}.
\end{proof}

We can now complete the proof of the main theorem by using nilpotence.
\begin{proof}[Completion of the proof of Theorem~\ref{thm:main}]
Suppose now that $T_0^p=0$ for a positive integer $p$. Then $T^p=a^{-p}T_0^p=0$. Take $d:=p+1$ and choose $k=k(m)$ by Lemma~\ref{lem:scale}. We use $h=h_{d,k}$ and $H=H_k$ as in \eqref{eq:filter-scales}. By \eqref{eq:bridge}, $A^d=0$. Applying \eqref{eq:filter-trace} in Lemma~\ref{lem:filter} and using \eqref{eq:lambda} and \eqref{eq:sel1}, we get
\begin{equation}\label{eq:nil}
             |\tr h(A)|\le d(d+1)\Lambda_k(A,H^{\frac{1}{d}})=o(1).
\end{equation}
By Lemma~\ref{lem:recover}, \eqref{eq:recover-A} holds for the same choice of $k$. Together with \eqref{eq:nil}, this proves both limits in \eqref{eq:two-limits}. By \eqref{eq:bridge},
\[
 \tr_X T=\tau(A)=\lim_{m\to\infty}\tr h_{d,k(m)}(A)=0.
\]
Thus $\tr_X T_0=a\tr_X T=0$, which proves Theorem~\ref{thm:main}(ii).
\end{proof}

\section{Finite nests and approximation in nuclear norm}\label{sec:nests}

\begin{proof}[Proof of Corollary~\ref{cor:nests}]
Let $X$ be as in Theorem~\ref{thm:main}. By duality of $\ell_2$-sums and finite dimensionality of the blocks,
\[
 X^*=\Big(\bigoplus_j E_j^*\Big)_{\ell_2},\quad
 X^{**}=\Big(\bigoplus_j E_j^{**}\Big)_{\ell_2}=X.
\]
As in Section~\ref{sec:q7body}, the block projections show that both $X$ and $X^*$ have the metric approximation property.

We verify that parts (i) and (ii) of Theorem~\ref{thm:main} also hold on $X^*$. For $Y=X$ or $Y=X^*$, let $\iota_Y:Y\to Y^{**}$ denote the canonical embedding, $\iota_Y(y)(g):=g(y)$. Here we use the Banach space adjoint. If $B=\sum_i y_i f_i^*$ is a nuclear representation on $Y$, then
\begin{align*}
 B^*g=&g\circ B=\sum_i g(y_i)f_i^*,\\
 B^*=&\sum_i f_i^*\,\iota_Y(y_i),\quad
 \sum_i\|f_i^*\|\,\|\iota_Y(y_i)\|=\sum_i\|f_i^*\|\,\|y_i\|<\infty.
\end{align*}
In particular,
\[
 \tr_{Y^*}B^*=\sum_i\iota_Y(y_i)(f_i^*)=\tr_Y B.
\]
For the operator $T$ in (i), $I-zT^*$ has inverse $((I-zT)^{-1})^*$ for every $z\in\C$. Thus $T^*$ is quasinilpotent and $\tr_{X^*}T^*=1$. To verify (ii), suppose that $B\in\N(X^*)$ and $B^p=0$. Then
\[
 B^*\in\N(X^{**})=\N(X),\quad (B^*)^p=0,\quad
 \tr_{X^*}B=\tr_X B^*=0
\]
by (ii) on $X$.

Fix $Y\in\{X,X^*\}$. Since $Y$ has the AP and satisfies Theorem~\ref{thm:main}(ii), it follows from \cite[Corollary~2(2)]{FJ} that $Y$ has the AP for every finite nest. On a reflexive space, the approximants for a prescribed nest can be chosen contractive \cite[Section~1]{FJ}, \cite[Lemma~7.1]{TSC}. Let $q:V\to V/U$ be the quotient map, $qv=v+U$, and let $\mathcal F$ be a finite nest in $V/U$. We apply these facts to the finite nest in $Y$
\[
 \{0,U,V,Y\}\ \cup\ \{q^{-1}(F):F\in\mathcal F\}.
\]
The resulting finite-rank contractions $P_\alpha$ induce finite-rank contractions $\widehat P_\alpha$ on $V/U$ preserving $\mathcal F$. For $v\in V$,
\[
 \widehat P_\alpha(qv)=q(P_\alpha v),\quad\|\widehat P_\alpha qv-qv\|\le\|P_\alpha v-v\|\to0.
\]
Since $\|\widehat P_\alpha\|\le1$, the convergence is uniform on compact sets. This proves (a).

For (b), recall that $X\notin\OO$ by Theorem~\ref{thm:main}(i). By \cite[Theorem~3.2]{FJ} there is a nest $\mathcal M$ in $X$ for which the AP fails. The space of finite-rank operators on $X$ is separable in operator norm since $X$ and $X^*$ are separable. For each $M\in\mathcal M$ the set
\[
 \{P:\rank P<\infty,\ P(M)\not\subseteq M\}
\]
is relatively open in that space. By second countability, the union of these open sets is the union of a countable subfamily. The corresponding subnest $\mathcal C$, with the endpoints adjoined, has exactly the same invariant finite-rank operators as $\mathcal M$. Hence $(X,\mathcal C)$ fails the approximation property and $\mathcal C$ must be infinite by (a).

Suppose now that $(X^*,\mathcal C^\perp)$ has the AP. By \cite[Lemma~7.1]{TSC} we may take finite-rank contractions $R_\alpha$ preserving $\mathcal C^\perp$ and converging pointwise in norm to $I_{X^*}$. By reflexivity, $R_\alpha^*$ acts on $X$. For $M\in\mathcal C$, $x\in M$ and $f\in M^\perp$,
\[
 f(R_\alpha^*x)=(R_\alpha f)(x)=0.
\]
Thus $R_\alpha^*$ preserves $\mathcal C$. For $x_1,\ldots,x_s\in X$ the tuples $(R_\alpha^*x_i)_{i=1}^s$ converge weakly to $(x_i)_{i=1}^s$ in $X^s$. Since the norm and weak closures of a convex set agree, for each $\varepsilon>0$ there is a finite convex combination
\[
 P=\sum_{h=1}^a t_h R_{\alpha_h}^*,\quad
 t_h\ge0,\quad\sum_{h=1}^a t_h=1,\quad
 \max_{1\le i\le s}\|Px_i-x_i\|<\frac{\varepsilon}{2}.
\]
This finite-rank contraction preserves $\mathcal C$. Taking the $x_i$ to form a finite $\varepsilon/4$-net in a compact set $K$, we obtain $\sup_{x\in K}\|Px-x\|<\varepsilon$, a contradiction.
\end{proof}

We next examine the ranks required to preserve successively larger finite subnests. Compare the finite-dimensional tests in \cite[Proposition~7.2 and Remark~7.3]{TSC}.

\begin{remark}\label{rem:rank}
Write $\mathcal C$ as an increasing union of finite subnests $\mathcal C_m$. There exist a finite set $K\subset X$ and $\varepsilon>0$ such that the least rank of a finite-rank contraction $P$ satisfying
\[
 P(M)\subseteq M\quad(M\in\mathcal C_m),\quad
 \max_{x\in K}\|Px-x\|\le\varepsilon
\]
tends to infinity with $m$.

Indeed, take a compact set $K_0\subset X$ and $\eta>0$ such that every finite-rank operator preserving $\mathcal C$ has error at least $\eta$ on $K_0$. Choose a finite $\eta/8$-net $K$ in $K_0$ and let $\varepsilon=\eta/2$. For a contraction $P$ satisfying the estimate on $K$ we have
\[
 \sup_{x\in K_0}\|Px-x\|\le\max_{y\in K}\|Py-y\|+\frac{\eta}{8}\|I-P\|
 \le\frac{3\eta}{4}.
\]

By Corollary~\ref{cor:nests}(a) each minimum is finite, and the minima are nondecreasing. If they were all at most some integer $s$, a sequence of minimizing contractions would have a cluster point in the weak operator topology, since $X$ is reflexive. This contraction preserves every member of $\mathcal C$ and satisfies the bound on $K$ by weak lower semicontinuity. Its rank is at most $s$ because all determinants $\det(f_i(Px_j))_{i,j=1}^{s+1}$, with $f_i\in X^*$ and $x_j\in X$, vanish along the sequence and hence at the cluster point. This contradicts the choice of $K_0$.
\end{remark}

For the first part of the next proof we adapt the argument for $(1)\Rightarrow(4)$ in \cite[Theorem~3.2]{FJ} to the finite nest of kernels of the powers of $N$.

\begin{proof}[Proof of Corollary~\ref{cor:q7-distance}]
For (i), write $N=\sum_i\lambda_i x_i f_i^*$ with $\lambda_i\ge0$, $\sum_i\lambda_i<\infty$ and $\|x_i\|,\|f_i^*\|\le1$. By Corollary~\ref{cor:nests}(a) there is a finite-rank contraction $P_m$ preserving the nest $(\ker N^j)_{j=0}^p$ and satisfying $\|P_mx_i-x_i\|\le1/m$ for $1\le i\le m$. Put $F_m=P_mN$. Then $F_m(\ker N^j)\subseteq\ker N^{j-1}$ for $1\le j\le p$, so $F_m^p=0$. Moreover,
\[
 \|F_m-N\|_{\N(X)}
 \le\frac{1}{m}\sum_{i\le m}\lambda_i+2\sum_{i>m}\lambda_i
 \to0.
\]

For (ii), use $T=S+uf^*$ from Section~\ref{sec:q7body}, where $f^*u=1$. Both $S$ and $T$ are quasinilpotent. By the block estimates there, with $c=8\exp(1)$,
\[
 (\Pi_s S)^{N_s}=0,\quad
 \|S-\Pi_s S\|_{\N(X)}
 \le c\sum_{j>s}\left(a_j^{-2}+\frac{a_j^2}{N_j}\right)\to0.
\]
To normalize the rank-one difference without changing the space, use Hahn--Banach to choose $\varphi\in X^*$ with $\varphi(u)=1$ and $\|\varphi\|\,\|u\|=1$. Set
\[
 V=I+u(f^*-\varphi),\quad V^{-1}=I-u(f^*-\varphi).
\]
Indeed, $[u(f^*-\varphi)]^2=0$. Since $Vu=u$ and $f^*V^{-1}=\varphi$, the operators $Q_0=VSV^{-1}$ and $Q_1=VTV^{-1}$ satisfy $Q_1-Q_0=u\varphi$. This is a projection of rank one and norm one. Both operators are quasinilpotent by similarity. The operators $V(\Pi_s S)V^{-1}$ belong to $\mathcal D_{\rm fin}$ and converge to $Q_0$ in nuclear norm by the ideal inequality. Thus $\tr_XQ_0=0$ and $\tr_XQ_1=1$. For $N\in\mathcal D$, we obtain from Theorem~\ref{thm:main}(ii)
\[
 \|Q_1-N\|_{\N(X)}\ge|\tr_X(Q_1-N)|=1.
\]
Since $Q_0$ is a limit of finite-rank nilpotents in nuclear norm,
\[
 \dist_{\N(X)}(Q_1,\mathcal D_{\rm fin})
 \le\|Q_1-Q_0\|_{\N(X)}=\|u\|\,\|\varphi\|=1.
 \qedhere
\]
\end{proof}

\section{A self-dual example and its finite powers}\label{sec:q7-finite-powers}

An operator on a direct sum can mix the summands, and its diagonal blocks need not be nilpotent even when the operator is nilpotent. We shall apply the trace estimate of Lemma~\ref{lem:filter} to a single matrix encoding the entire nuclear representation.

\begin{proposition}\label{prop:q7-finite-powers}
The coordinates in Theorem~\ref{thm:main} can be chosen so that, for every positive integer $r$, the space
\[
 Y_r:=\Big(\bigoplus_{\ell=1}^r (X\oplus_2 X^*)\Big)_{\ell_2}
\]
is linearly isometric to its dual. Every nilpotent nuclear operator on $Y_r$ has trace zero, and some quasinilpotent nuclear operator on $Y_r$ has trace one.
\end{proposition}

\begin{proof}
We first choose the coordinates simultaneously for all $r$. Write $B^{\mathsf t}$ for the ordinary transpose of a matrix in the specified bases. For fixed $r$ put
\[
 \widetilde U_j:=\bigoplus_{\ell=1}^r(U_j\oplus U_j^{\mathsf t}),
 \quad
 \widetilde U:=\bigoplus_{j\in\mathcal I_k}\widetilde U_j,
 \quad
 \widetilde{\mathcal H}_k:=\bigoplus_{j\in\mathcal I_k}\C^{2rN_j}.
\]
We first verify Lemma~\ref{lem:random} with $\widetilde U$, $\widetilde{\mathcal H}_k$ and $2r q_k$ in place of $U$, $\mathcal H_k$ and $q_k$, keeping the bound $\|Z\|_2^2\le k^3$. The independent Haar variables in \eqref{eq:concentration} are still the original $W_j$ of orders $N_j$. Within a block all copies use the same $W_j$. Replacing $W_j$ by $W_jD_j$ as in Section~\ref{sec:random} changes the signs of both $U_j$ and $U_j^{\mathsf t}$. Thus the variable $\Phi_V$ in \eqref{eq:clipped-parameter} still has mean zero for each deterministic $V$. For two choices of the Haar variables we have
\[
 \|\widetilde U(W)-\widetilde U(\widehat W)\|_2^2
 =2r\sum_{j\in\mathcal I_k}\|U_j(W_j)-U_j(\widehat W_j)\|_2^2
 \le 8r\,\dist(W,\widehat W)^2.
\]
The Lipschitz bound for $\Phi_V$ therefore gains a factor $\sqrt{2r}$. Since $N_{\min}\ge\sqrt n$, the bound in \eqref{eq:dev} becomes
\[
 \prob\left\{|\Phi_V|>\frac{1}{k}\right\}
 \le 4\exp\!\left(-\frac{c_{d,r}n^{\frac{3}{2}}}{k^{40d+15}}\right)
\]
for some $c_{d,r}>0$.

The reduction to positive matrices now takes place in dimension at most $8rn^4$, and each vector in \eqref{eq:convex} has support of size at most $2r q_k$. With the same $\delta$ and sample size $a$ as in Lemma~\ref{lem:net}, the same argument yields
\[
 \log|\mathcal A_k|
 \lesssim a(2r q_k)\log\left(\frac{Crn^4 k^3}{\delta}\right)=n^{1+o(1)}.
\]
For fixed $d,r$ the union bound is therefore summable in $k$. Repetition and transposition preserve the largest entry in modulus, so the upper bound in \eqref{eq:linear} gains a factor of $2r$ and still tends to zero. The rank bound $n/k^7$ for $V-V'$ uses only $\tr V\le k^3$. The estimates in \eqref{eq:clipped} and the passage from the net to all $V$ thus apply with the same truncation level $k^{10}/n$. This proves the asserted version of \eqref{eq:uniform}. We choose the unitaries in Section~\ref{sec:last} on the intersection of the original events of probability one and these events for all positive integers $d,r$. This countable intersection has probability one.

\emph{The matrix of a nuclear representation on $Y_r$.} Fix $r$ and suppose $T\in\N(Y_r)$ satisfies $T^p=0$ for some integer $p\ge1$. By homogeneity we may assume
\[
 T=\sum_i\lambda_i z_i \xi_i,\quad \lambda_i\ge0,\quad
 \sum_i\lambda_i\le1,\quad \|z_i\|,\|\xi_i\|\le1
\]
as in \eqref{eq:normalization}, where $\xi_i$ denotes a functional on $Y_r$. Write the vectors and functionals as
\[
 z_i=(x_{i\ell},\psi_{i\ell})_{\ell=1}^r,\quad
 \xi_i=(\varphi_{i\ell},\iota_X y_{i\ell})_{\ell=1}^r,
\]
where $x_{i\ell},y_{i\ell}\in X$, $\psi_{i\ell},\varphi_{i\ell}\in X^*$ and $\iota_X:X\to X^{**}$ is the canonical isometry onto $X^{**}$. The simultaneous truncations to the first finitely many blocks in each copy of $X$ and $X^*$ are finite-rank contractions converging pointwise to the identity. Thus $Y_r$ has the metric approximation property. Applying \eqref{eq:matrix} and \eqref{eq:bridge} to $T$ on $Y_r$, we obtain
\[
 A=\big(\sqrt{\lambda_i\lambda_h}\,\xi_i(z_h)\big)_{i,h\ge1},
 \quad \tau(A)=\tr_{Y_r}T,\quad A^{p+1}=0.
\]
Since $(\iota_X y_{i\ell})(\psi_{h\ell})=\psi_{h\ell}(y_{i\ell})$, we have
\[
 A=\sum_{\ell=1}^r\big(A_\ell+(A'_\ell)^{\mathsf t}\big),
\]
where
\begin{align*}
 (A_\ell)_{ih}=&\sqrt{\lambda_i\lambda_h}\,\varphi_{i\ell}(x_{h\ell}),\\
 (A'_\ell)_{ih}=&\sqrt{\lambda_i\lambda_h}\,\psi_{i\ell}(y_{h\ell}).
\end{align*}
Each of $A_\ell,A'_\ell$ comes from a normalized representation on $X$. Apply Lemma~\ref{lem:split} to these $2r$ matrices before transposition. Let $\mu_j$ be the sum of their respective quantities at block $j$ in that lemma. Both direct sum norms enter the estimate
\begin{align*}
 \sum_j\mu_j=&\sum_i\lambda_i\sum_{\ell=1}^r
 \big(\|x_{i\ell}\|^2+\|\psi_{i\ell}\|^2
       +\|\varphi_{i\ell}\|^2+\|y_{i\ell}\|^2\big)\\
 =&\sum_i\lambda_i\big(\|z_i\|^2+\|\xi_i\|^2\big)\le2.
\end{align*}

Transposition preserves singular values and diagonal entries. Moreover,
\[
 (Y^*Z)^{\mathsf t}=(\overline Z)^*\overline Y,\quad
 (F^*U_jS)^{\mathsf t}=(\overline S)^*U_j^{\mathsf t}\overline F .
\]
The column norms in \eqref{eq:onecost} are invariant under conjugation. Consequently the combined remainder $R$ has the form \eqref{eq:oneform} with at most $4r$ mixed terms per $j$ and $\sum_{j,\alpha}|c_{j,\alpha}|\le4\sum_j\mu_j$. For each $j$ stack the sparse factors vertically, using $\overline F,\overline S$ in place of $S,F$ for the transposed terms. Denote the resulting maps by $S_j,F_j$. Then
\[
 A=R+\sum_j B_j,\quad B_j=F_j^*\widetilde U_j S_j,\quad
 \|S_j\|_2^2+\|F_j\|_2^2\le a_j^2\mu_j .
\]
Each column of either map has at most $2rK_j$ nonzero entries. We have $\rank B_j\le2r\,2^j$ and $\|B_j\|_1\le a_j^2\mu_j$. Adding the estimates in \eqref{eq:smallB}, we obtain
\[
 \|B_j\|_2+\sum_i |(B_j)_{ii}|\lesssim\mu_j2^{-\frac{j}{3}}.
\]
In particular \eqref{eq:diagonal-split} holds for the combined matrix.

\emph{Recovery of the trace.} We check the effect of the larger number of terms on Lemma~\ref{lem:one}. The proof of \eqref{eq:kyfan} uses only the summability of the coefficients and the estimates for a single pair. The common projection in \eqref{eq:projector-size} now has rank at most $(2+4rm^7)n\le2^{3m}$ for large $m$. In \eqref{eq:projection-change} each index occurs at most $1+\log_2(3+4rm^7)=O_r(\log m)$ times. In Lemma~\ref{lem:pair} the contribution of $Z_k^-$ is at most a constant times $m^b m^{-15}(2+4rm^7)^{1/2}=o(1)$. The estimate for the small rows still applies by the bound $2^{3m}$, and the overlap for $Z_k^0$ depends only on its singular value interval. Thus the same dominated convergence argument proves \eqref{eq:oneavg}.

Set $d=p+1$. Stack the maps over $j\in\mathcal I_k$ as in Lemma~\ref{lem:random}. Each column of the resulting map $Z$ has at most $2r q_k$ nonzero entries, and
\[
 \|Z\|_2^2\le\sum_{j\in\mathcal I_k}a_j^2\mu_j
 \le2\max_{j\in\mathcal I_k}a_j^2
 =O(k\log^2(k+2))\le k^3
\]
eventually. Thus \eqref{eq:window} follows from the uniform estimate proved above. In Lemmas~\ref{lem:scale} and~\ref{lem:recover} the bounds on the sum of the trace norms up to $8m$ and the Hilbert--Schmidt tail are unchanged. The sum over $j<k/2$ has rank at most $4r\sqrt n$, so its contribution after division by $n$ is $O_r(n^{-1/2})$. We can therefore choose $k=k(m)$ as in \eqref{eq:sel1}--\eqref{eq:sel2}. By \eqref{eq:account} and Lemma~\ref{lem:filter}(ii), applied with $A^d=0$ at these same scales, we conclude that
\[
 \tr_{Y_r}T=\tau(A)=\lim_{m\to\infty}\tr h_{d,k(m)}(A)=0.
\]

Finally, extend the operator in Theorem~\ref{thm:main}(i) from the first copy of $X$ by zero. The extension is quasinilpotent and nuclear on $Y_r$ and has trace one. Reflexivity of $X$ makes $(x,\psi)\mapsto(\psi,\iota_X x)$ a linear isometry from $X\oplus_2 X^*$ onto its dual. Applying it in each coordinate establishes the asserted isometry for $Y_r$.
\end{proof}

The same two trace conclusions hold for any nonempty finite $\ell_2$-sum of copies of $X$ and $X^*$. Such a sum is a coordinate summand of some $Y_r$, so a nilpotent nuclear operator on it extends by zero to one on $Y_r$ with the same trace. For the other conclusion we use a single summand and the operator in Theorem~\ref{thm:main}(i) or its adjoint, as in the proof of Corollary~\ref{cor:nests}.
\\

\noindent{\bf AI Statement.} During the preparation of this paper, the authors used AI tools to assist in developing the proof strategies, and improve the language and exposition.  GPT-6.3 Astra were used to complete the proofs. Suggestions from these AI interactions were subsequently examined, reformulated, incorporated into the manuscript and independently verified by the authors. The authors take full responsibility for all mathematical content in the final manuscript.

\end{document}